\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{natbib}
\hypersetup{pdftitle={Ten thousand trained neural networks, each with a short program and a proof of how well it fits},
  pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\nPilot}{500}
\newcommand{\nStageOne}{1,000}
\newcommand{\nTrainRest}{7,600}
\newcommand{\nTrainLarge}{8,600}

\newcommand{\nDev}{1,075}
\newcommand{\nTest}{1,075}
\newcommand{\nHard}{1,000}
\newcommand{\nMain}{11,250}

\newcommand{\nValueMain}{1,463}
\newcommand{\pctValueMain}{13.0}

\newcommand{\nRuleGenMain}{8,553}
\newcommand{\pctRuleGenMain}{76.0}
\newcommand{\nAllEntries}{13,904}
\newcommand{\nFitGenMain}{2,697}
\newcommand{\fitGenShapes}{16, 32-32, 24-24-24, 100-100}
\newcommand{\nLoopMain}{4,010}
\newcommand{\pctLoopMain}{35.6}
\newcommand{\nRuleKinds}{11}
\newcommand{\pctRuleKindMax}{22.1}
\newcommand{\pctShapeMax}{15.5}

\newcommand{\pctDTwoPilot}{50.8}

\newcommand{\fitEpochsMedian}{40}
\newcommand{\fitEpochsMin}{5}
\newcommand{\fitEpochsMax}{400}
\newcommand{\fitStepsMedian}{1,410}
\newcommand{\fitAccMedian}{99.7}
\newcommand{\ruleAgreeMedian}{99.81}
\newcommand{\sampledMedian}{0.25}
\newcommand{\pctSampledLeTenth}{20.0}
\newcommand{\progConstMedian}{9}
\newcommand{\progLinesMedian}{8}
\newcommand{\progConstMax}{78}
\newcommand{\progLinesMax}{22}
\newcommand{\nNearDropDev}{159}
\newcommand{\nNearDropTest}{147}
\newcommand{\nNearDropAll}{306}
\newcommand{\nSelectRounds}{6}
\newcommand{\nRefBench}{62}
\newcommand{\nRefTOne}{200}
\newcommand{\nRefTThree}{200}
\newcommand{\nRefHeld}{2,100}
\newcommand{\nRefAll}{2,562}
\newcommand{\nLeakChecks}{5}
\newcommand{\nLeakViolations}{0}
\newcommand{\leakViolationsWord}{violations}
\newcommand{\nPlantedPairs}{827}
\newcommand{\nPlantedPairsTrain}{661}
\newcommand{\nPlantedPairsDev}{83}
\newcommand{\nPlantedPairsTest}{83}
\newcommand{\nPlantedNets}{1,654}
\newcommand{\nPlantedQuota}{1,000}
\newcommand{\nPlantedCells}{240}
\newcommand{\nPlantedShort}{173}
\newcommand{\nPlantedShortCells}{50}
\newcommand{\nPlantedEmptyCells}{33}

\newcommand{\nPlantedCellsPerShapeD}{24}
\newcommand{\nPlantedShortEightDTwo}{6}
\newcommand{\nPlantedShortEightDThree}{22}
\newcommand{\nPlantedShortSixteenDTwo}{3}
\newcommand{\nPlantedShortSixteenDThree}{19}

\newcommand{\nPlantedPassedOver}{54}

\newcommand{\nPlantedPairsThirtyTwo}{200}

\newcommand{\nProvenTest}{1,038}

\newcommand{\nAttMain}{11,250}

\newcommand{\nProvenMain}{10,798}
\newcommand{\pctProvenMain}{96.0}
\newcommand{\nTimeoutMain}{442}
\newcommand{\nOtherMain}{10}
\newcommand{\nTimeoutCpuMain}{231}
\newcommand{\nTimeoutBoxesMain}{196}
\newcommand{\nTimeoutTimeMain}{6}
\newcommand{\nTimeoutDepthMain}{9}

\newcommand{\finNoteMain}{}
\newcommand{\openNoteMain}{}
\newcommand{\nAttHard}{1,000}

\newcommand{\nProvenHard}{515}
\newcommand{\pctProvenHard}{51.5}
\newcommand{\nTimeoutHard}{483}
\newcommand{\nOtherHard}{2}
\newcommand{\nTimeoutCpuHard}{432}

\newcommand{\finNoteHard}{}
\newcommand{\openNoteHard}{}
\newcommand{\nAttPlanted}{1,654}

\newcommand{\nProvenPlanted}{1,541}
\newcommand{\pctProvenPlanted}{93.2}

\newcommand{\finNotePlanted}{}
\newcommand{\openNotePlanted}{}
\newcommand{\pctProvenDTwo}{99.0}

\newcommand{\pctProvenDThree}{91.6}

\newcommand{\pctProvenArgmax}{95.6}
\newcommand{\pctProvenValue}{98.7}
\newcommand{\nPlantedBothProven}{747}
\newcommand{\nPlantedBothProvenTest}{73}
\newcommand{\nProvenTrain}{8,727}

\newcommand{\nProvenDev}{1,033}
\newcommand{\pctProvenShapeMax}{15.9}
\newcommand{\pctProvenRuleMax}{22.5}

\newcommand{\cellLowest}{24-24-24, $d=3$}
\newcommand{\pctCellMinDTwo}{97.5}

\newcommand{\pctCellMinDThree}{82.9}
\newcommand{\pctCellMaxDThree}{97.9}
\newcommand{\pctRuleLowest}{87.5}
\newcommand{\ruleLowest}{tables}
\newcommand{\pctRuleHighest}{100.0}
\newcommand{\ruleHighest}{clipped forms}
\newcommand{\pctFailDThree}{85}
\newcommand{\pctCpuDThree}{91}
\newcommand{\nBoundTenth}{1,155}
\newcommand{\pctBoundTenth}{12.3}

\newcommand{\nArgmaxProvenMain}{9,354}
\newcommand{\boundMedian}{0.5}
\newcommand{\pctBoundLeThreeTenths}{42.9}

\newcommand{\lowTargetMedian}{0.5}

\newcommand{\pctAtLowTarget}{98.9}
\newcommand{\nBelowLowTarget}{25}
\newcommand{\nValueProvenMain}{1,444}
\newcommand{\undecMedian}{232}

\newcommand{\givenUpMedian}{0.47}

\newcommand{\cpuMedianMain}{151}
\newcommand{\cpuMeanMain}{1,123}

\newcommand{\cpuHoursAll}{6,436}
\newcommand{\pricePerVcpuHour}{0.0159}
\newcommand{\MachineDollars}{240}
\newcommand{\dollarsAll}{102}
\newcommand{\centsMedianMain}{0.07}
\newcommand{\pctCpuInTimeouts}{29}
\newcommand{\nProvenCards}{10,798}
\newcommand{\nAxiomsOk}{10,798}
\newcommand{\kernelMedian}{30}
\newcommand{\kernelMaxHours}{2.0}
\newcommand{\pctKernelOverHour}{1.7}
\newcommand{\proofMBMedian}{0.1}
\newcommand{\proofMBMax}{10}
\newcommand{\proofGBTotal}{12.5}
\newcommand{\cleanEntries}{13}
\newcommand{\cleanMedian}{14}
\newcommand{\cleanMax}{1,000}
\newcommand{\cleanUnderThirty}{9}
\newcommand{\cleanUnpackSec}{31}
\newcommand{\cleanUnpackGB}{8.8}
\newcommand{\cleanLibrarySec}{85}
\newcommand{\cleanSetupMin}{2}
\newcommand{\bundleGB}{2.62}
\newcommand{\cleanVcpus}{8}
\newcommand{\cleanMemGB}{31}
\newcommand{\scoreSeconds}{204}
\newcommand{\scoreEntries}{500}
\newcommand{\nBaseEntries}{1,038}
\newcommand{\pctSampledAFive}{2.1}

\newcommand{\pctSampledATwenty}{32.0}

\newcommand{\pctSampledAEighty}{89.3}

\newcommand{\pctSampledBTen}{54.1}
\newcommand{\pctSampledBTwenty}{77.0}

\newcommand{\pctSampledBRef}{38.8}

\newcommand{\pctSampledDTwenty}{69.0}

\newcommand{\pctSampledDRef}{43.5}

\newcommand{\pctPassA}{89.3}
\newcommand{\pctPassC}{7.1}
\newcommand{\pctPassD}{71.4}
\newcommand{\pctSampledBestFive}{15.1}
\newcommand{\pctProvenBestFive}{14.2}
\newcommand{\pctProvenAFive}{1.9}

\newcommand{\pctProvenATwenty}{30.3}

\newcommand{\pctProvenAEighty}{38.3}

\newcommand{\pctProvenBTwenty}{68.9}

\newcommand{\pctProvenBEighty}{38.3}

\newcommand{\pctProvenCTwenty}{5.9}

\newcommand{\pctProvenDTwenty}{66.2}

\newcommand{\nFrontierNets}{160}
\newcommand{\pctSubSampledAFive}{2.5}

\newcommand{\pctSubSampledAEighty}{90.0}
\newcommand{\pctSubSampledARef}{20.0}
\newcommand{\pctSubSampledDFive}{11.9}

\newcommand{\pctSubSampledDEighty}{70.0}
\newcommand{\pctSubSampledDRef}{39.4}
\newcommand{\nFrontierDone}{160}

\newcommand{\nFrontierCutOpus}{16}
\newcommand{\pctFrontierOpusFive}{27.5}

\newcommand{\pctFrontierOpusEighty}{81.9}

\newcommand{\pctFrontierOpusRef}{61.9}

\newcommand{\nFrontierRefusalsOpus}{1}
\newcommand{\nFrontierCutDeepOpus}{16}
\newcommand{\usdPerReadingOpus}{0.47}
\newcommand{\nFrontierCutArgon}{61}

\newcommand{\pctFrontierArgonEighty}{61.9}

\newcommand{\nFrontierCutDeepArgon}{59}

\newcommand{\nFrontierCutDeepSeek}{48}

\newcommand{\pctFrontierDeepSeekEighty}{58.8}

\newcommand{\nFrontierCutDeepDeepSeek}{46}

\newcommand{\nFrontierCutSonnet}{23}

\newcommand{\pctFrontierSonnetEighty}{68.8}

\newcommand{\nFrontierCutDeepSonnet}{23}

\newcommand{\frontierCutNote}{none of them returned a program}

\newcommand{\nFrontierDeepNets}{60}
\newcommand{\nFrontierDeepFailAll}{218}
\newcommand{\nFrontierDeepCutAll}{144}
\newcommand{\usdFrontierAll}{278.66}
\newcommand{\usdFrontierDry}{2.21}
\newcommand{\bestProvenMethod}{Claude Opus 5.6 in one attempt}
\newcommand{\pctBestProvenRef}{57.5}
\newcommand{\pctBestProvenTen}{51.9}

\newcommand{\nDiscordOpusArgon}{23 against 12}
\newcommand{\pMcNemarOpusArgon}{0.09}
\newcommand{\nDiscordOpusSearch}{54 against 23}
\newcommand{\pMcNemarOpusSearch}{0.0005}
\newcommand{\nDiscordOpusArgonAny}{25 against 5}
\newcommand{\pMcNemarOpusArgonAny}{< 0.001}
\newcommand{\nTestFitSmooth}{74}
\newcommand{\nTestFitForm}{186}
\newcommand{\pctProvenARefRuleGen}{20.3}
\newcommand{\nTestRuleGen}{778}
\newcommand{\pctProvenARefFitGen}{3.8}
\newcommand{\nTestFitGen}{260}
\newcommand{\pctProvenBRefRuleGen}{34.1}
\newcommand{\pctProvenBRefFitGen}{43.1}
\newcommand{\pctFitProvenRefFr}{20.0}
\newcommand{\pctSearchProvenRefFr}{38.1}
\newcommand{\pctReaderProvenRefFr}{35.6}
\newcommand{\pctProvenBUnionFive}{11.2}
\newcommand{\pctProvenBUnionTen}{51.3}
\newcommand{\pctProvenBUnionTwenty}{72.4}
\newcommand{\pctProvenBUnionForty}{77.0}
\newcommand{\pctProvenBUnionEighty}{77.3}
\newcommand{\pctReaderCMaxShape}{9.0}
\newcommand{\pctOpusOneLayer}{72.0}
\newcommand{\pctOpusDeep}{30.0}
\newcommand{\pctArgonOneLayer}{80.0}
\newcommand{\pctArgonDeep}{0.0}
\newcommand{\opusWorstShapes}{100-100 and 24-24-24}
\newcommand{\pctOpusWorstShape}{20.0}
\newcommand{\pctOpusBestShape}{84.0}
\newcommand{\fitCpuMedian}{50}
\newcommand{\fitCpuMax}{71}
\newcommand{\nFitOverrun}{38}
\newcommand{\tuneCpuMax}{60.1}
\newcommand{\nRejectedA}{320}
\newcommand{\nFinishedBaseA}{927}
\newcommand{\nRejectedBFive}{0}

\newcommand{\nRejectedBTen}{0}

\newcommand{\nRejectedBTwenty}{43}
\newcommand{\nFinishedBaseBTwenty}{799}
\newcommand{\nRejectedBForty}{193}
\newcommand{\nFinishedBaseBForty}{896}

\newcommand{\nRejectedC}{0}

\newcommand{\nRejectedD}{6}
\newcommand{\nFinishedBaseD}{741}
\newcommand{\nUntranslatedFrontier}{44}
\newcommand{\nFrontierProvePrograms}{434}
\newcommand{\nRejectedFrontier}{2}
\newcommand{\lengthCurveWhat}{proven}
\newcommand{\readoutPoints}{10,000}

\newcommand{\pctReadoutArgmax}{97.1}
\newcommand{\pctReadoutArgmaxBase}{52.0}
\newcommand{\pctReadoutArgmaxSwapped}{34.6}

\newcommand{\pctReadoutValue}{62.7}
\newcommand{\pctReadoutValueBase}{12.7}
\newcommand{\pctReadoutValueSwapped}{9.3}
\newcommand{\pctReadoutShapeMin}{95.8}
\newcommand{\pctReadoutShapeMax}{97.8}
\newcommand{\nPlantedTaskPairs}{73}
\newcommand{\nPlantedStatesA}{8}

\newcommand{\nPlantedFalseA}{0}
\newcommand{\pctPlantedStatesA}{11.0}
\newcommand{\ciPlantedStatesA}{4.9--20.5}
\newcommand{\nPlantedStatesC}{0}

\newcommand{\nPlantedFalseC}{0}

\newcommand{\ciPlantedStatesC}{0.0--4.9}
\newcommand{\nPlantedStatesD}{1}

\newcommand{\nPlantedFalseD}{0}

\newcommand{\ciPlantedStatesD}{0.0--7.4}

\newcommand{\plantedCheckPointsMin}{400}
\newcommand{\plantedCheckPointsSmallBin}{566}
\newcommand{\plantedCheckPointsLargeBin}{3,039}
\newcommand{\pctPlantedMissedSmallK}{6.8}

\newcommand{\plantedMissLargeKPhrase}{misses none of the regions}
\newcommand{\nPlantedStatesInvalidA}{0}
\newcommand{\nPlantedFalseInvalidA}{15}
\newcommand{\nPlantedStatesInvalidC}{0}
\newcommand{\nPlantedFalseInvalidC}{20}
\newcommand{\nPlantedStatesInvalidD}{0}
\newcommand{\nPlantedFalseInvalidD}{17}
\newcommand{\nProveItNotProven}{515}
\newcommand{\nProveItNotProvenPlanted}{100}
\newcommand{\nProveItPool}{1,515}
\newcommand{\nPilotNotProven}{44}
\newcommand{\nPilotTestAProven}{9}
\newcommand{\figShapesNote}{}
\newcommand{\nFindEntries}{8,057}
\newcommand{\nFindDrawn}{2,623}

\newcommand{\pctFindBoundary}{98.3}
\newcommand{\pctFindBoundaryDTwo}{98.0}
\newcommand{\pctFindBoundaryDThree}{98.7}
\newcommand{\pctFindPilotBoundary}{98.0}
\newcommand{\findBandMedian}{0.0048}
\newcommand{\findBandTen}{0.0017}
\newcommand{\findBandNinety}{0.0108}
\newcommand{\findBandMaxShape}{0.0064}

\newcommand{\pctFindBandSide}{0.24}
\newcommand{\pctFindIslandEntries}{36.8}
\newcommand{\pctFindIslands}{1.7}
\newcommand{\nFindIslandChecked}{61,172}

\newcommand{\pctFindIslandReal}{62.5}
\newcommand{\pctFindIslandRealDTwo}{77.6}
\newcommand{\pctFindIslandRealDThree}{41.7}

\newcommand{\pctFindPilotIslandReal}{67.4}
\newcommand{\pctFindPilotIslandRealDThree}{43.6}
\newcommand{\nFindNoneThreeBoxes}{568}
\newcommand{\nFindPilotNoneThreeBoxes}{1}
\newcommand{\nRuleTwelveNets}{62}
\newcommand{\nRuleTwelvePoints}{622,376}
\newcommand{\ruleTwelveNearRatio}{0.25}
\newcommand{\ruleTwelveRatio}{0.49999997}
\newcommand{\ruleTwelveOpsBillion}{10.2}
\newcommand{\nRuleTwelveUnits}{34,111,760}
\newcommand{\nRuleTwelveIntervalUnits}{2}
\newcommand{\nRuleTwelveScan}{13,904}
\newcommand{\ruleTwelveMaxWeight}{64.47}
\newcommand{\ruleTwelveMaxValue}{14,429}

\newcommand{\ruleTwelveSamplePhrase}{one or two for each shape, input dimension and output kind of the parts outside the test split}
\newcommand{\nBindProven}{12,854}
\newcommand{\nBindPassed}{12,854}
\newcommand{\nBindFaultCopies}{5}
\newcommand{\nPlantedFrOrder}{146}
\newcommand{\nPlantedFrStarted}{24}
\newcommand{\nPlantedFrPairs}{12}
\newcommand{\nPlantedFrRefusals}{3}
\newcommand{\usdPlantedFr}{54.81}
\newcommand{\nPlantedFrAttempts}{48}
\newcommand{\nPlantedFrAfterStop}{18}

\newcommand{\nPlantedFrTranslationRefused}{3}
\newcommand{\nPlantedFrOpusStates}{3}
\newcommand{\ciPlantedFrOpusStates}{5.5--57.2}

\newcommand{\nPlantedFrOpusFalse}{0}
\newcommand{\nPlantedFrOpusCut}{6}

\newcommand{\nPlantedFrOpusPassed}{12}
\newcommand{\nPlantedFrOpusToProver}{5}
\newcommand{\nPlantedFrOpusProven}{3}

\newcommand{\nPlantedFrArgonStates}{2}
\newcommand{\ciPlantedFrArgonStates}{2.1--48.4}

\newcommand{\nPlantedFrArgonFalse}{0}
\newcommand{\nPlantedFrArgonCut}{16}

\newcommand{\nPlantedFrArgonPassed}{7}
\newcommand{\nPlantedFrArgonToProver}{3}
\newcommand{\nPlantedFrArgonProven}{2}

\newcommand{\exampleId}{g2\_7050018510}
\newcommand{\exampleBoundPct}{0.2}
\newcommand{\exampleBoundFrac}{1/500}
\newcommand{\exampleBoxes}{37}
\newcommand{\exampleDiffer}{10}
\newcommand{\exampleGridPoints}{25,921}
\newcommand{\exampleCaption}{One entry of the set, \exampleId{} of the training split: a network with one hidden layer of 8 units (51 parameters) and 3 classes, trained on a half-plane cascade. Left, the network's classes and, middle, the program's classes, at 161 $\times$ 161 grid points (light blue, orange and dark blue: classes 0, 1 and 2); the program's boundary is drawn in black. Right, the \exampleBoxes{} boxes the search left undecided, over the program's boundary, darker where more of the box is undecided (in all 0.19\% of the square), and the \exampleDiffer{} of the \exampleGridPoints{} grid points where network and program differ, all inside these boxes, next to the program's boundary. Below, the program as it is, and its theorem.}
\newcommand{\nAcasEncoders}{5}
\newcommand{\nAcasNets}{45}
\newcommand{\pctAcasLow}{9.7}
\newcommand{\pctAcasHigh}{25.5}
\newcommand{\pctAcasBase}{87.9}
\newcommand{\nAcasAbove}{0}
\newcommand{\nBudgetGapEntries}{8,451}
\newcommand{\pctBudgetGapMedian}{0.020}
\newcommand{\pctBudgetGapNinety}{0.064}
\newcommand{\pctBudgetGapMax}{0.33}
\newcommand{\nLeafProofs}{21}
\newcommand{\nLeafDecided}{53,587}
\newcommand{\nLeafTheorems}{848}
\newcommand{\nLeafControl}{5}

\title{Ten thousand trained neural networks, each with a short program and a proof of how well it fits}
\author{Tejasvi Singh Tomar\\ \small ORCID 0000-0003-4668-3639\\ \small paper DOI \href{https://doi.org/10.5281/zenodo.25858389}{10.5281/zenodo.25858389}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Methods that claim to say what a trained network computes are hard to test: the right answer is unknown. We release Proven
Networks, whose main part holds \nProvenMain{} conventionally trained ReLU networks with two or three inputs, each with a short program
and a kernel-checked Lean~4 proof that bounds how much the two may differ. For a network that picks a class, they differ on at most
1\% of the input cube, and at most \boundMedian\% for the median network, for the stored float32 weights in real arithmetic and
under a float32 rounding model. The best-scoring of four current language models reads the weights once and writes, for
\pctBestProvenRef\% of \nFrontierDone{} test networks it has never seen, a program that is no longer than ours and is then proven;
it fails more often on deeper networks. The proof search leaves nearly all of its undecided volume along the program's class boundaries
(\pctFindBoundary\%), as expected where a network follows its program; away from the boundaries, in \pctFindIslandReal\% of the
checked pockets, the network does differ. Four tasks come with training, development and test parts, test programs
withheld. The networks are small and trained on synthetic rules; larger networks remain open.

\end{abstract}

\section{Introduction}\label{sec:intro}
Interpretability methods try to read a trained neural network's weights and say what it computes, often as a short program.
We trained about ten thousand small neural networks, with two or three inputs and at most 200 hidden units, conventionally,
and paired each with a short program (for most, the rule it was trained on; for the rest, a program fitted to the network) and a
proof, checked by a computer, that bounds how much the network and the program can differ. Anyone can check
most entries in seconds to minutes and the largest in a few hours, and the set can be used to test methods that claim to say what a network computes.
We call the collection Proven Networks.
Figure~\ref{fig:sizecut} shows how well current methods do, by network size.

Such methods are hard to test because, for a trained network, the right answer is not known. Networks compiled from programs
have a known program \citep{lindner2023tracr,thurnherr2024tracrbench}, but they are not trained, and a method that reads them
back \citep{thurnherr2024decompiling} learns how the compiler writes weights. For trained networks, benchmarks offer circuits that
training was made to use \citep{gupta2025interpbench}, tests of causal variables \citep{mueller2025mib}, networks that are readable
by construction \citep{friedman2023transformerprograms}, or programs checked on samples \citep{michaud2024mips}. None of these
bounds, for a conventionally trained network, how much a given program differs from it over all of its inputs.

\begin{figure}[!tb]
\centering
\includegraphics{figures/fig_sizecut.pdf}
\caption{The share of test networks with a proven program within the size of the reference program, by shape ordered by the median number of
parameters, per method ((a) fitting search, (b) the same search under a length limit, (d) a trained reader with its constants tuned), with
95\% intervals; the frontier models on their \nFrontierDone{} networks, the other methods on
\nBaseEntries{}; in the right panel, thin grey lines repeat (b) and (d) on the frontier models' networks. On the networks with two or three hidden layers, \nFrontierDeepCutAll{} of the frontier models' \nFrontierDeepFailAll{}
misses are attempts cut off at the output limit. The trained reader without tuning, (c), reaches at most \pctReaderCMaxShape\% on any
shape and is left out. The split by shape is not preregistered.}
\label{fig:sizecut}
\end{figure}

A few recent works prove statements about trained networks with a proof assistant \citep{dsouza2026guaranteed,lince2026trainednetwork,naughton2026verifiedcircuits,brucker2023verifying,tomar2026proving}.
Two of them prove what our theorems do not, exactly what a network computes on every input of a finite domain: for 126 networks
of one task \citep{lince2026trainednetwork} and for 24 small transformers \citep{tomar2026proving}.
None of them is a large collection, and the 126 networks share one task (modular addition, with three moduli) instead of each having a
program of its own:
the largest group of trained networks with a short program of their own and a proof is the 64 of our earlier work.
Table~\ref{tab:near} sets them side by side, and Appendix~\ref{app:related} describes them.

\begin{table}[t]
\centering
\footnotesize
\caption{Trained or imported networks with machine-checked statements about their weights. ``Bound'' means a proven upper bound on the share
of inputs where network and program differ; ``equality'' means the network is proven to compute the stated function on every
input of its domain, or to fail exactly on listed inputs.}\label{tab:near}
\begin{tabular}{@{}p{2.7cm}p{1.6cm}p{3.0cm}p{5.2cm}p{1.8cm}@{}}
\toprule
\raggedright Work & \raggedright Networks & \raggedright Trained on & \raggedright What is proven & \raggedright Checked by\tabularnewline
\midrule
\raggedright \citet{dsouza2026guaranteed} & \raggedright 6 & \raggedright largest of $K$ tokens & \raggedright input families proven right or wrong (five at every length), thresholds, accuracy bounds; weights rounded to $2^{-10}$ & \raggedright Lean kernel\tabularnewline
\raggedright \citet{lince2026trainednetwork} & \raggedright 3, and 126 in a sweep & \raggedright modular and binary addition & \raggedright equality on every input, or exactly listed failures; integer weights & \raggedright Lean kernel\tabularnewline
\raggedright \citet{naughton2026verifiedcircuits} & \raggedright 2 & \raggedright bracket matching & \raggedright a circuit meets its specification at every length and gives the networks' answers on all inputs & \raggedright Lean (circuit); script (weights)\tabularnewline
\raggedright \citet{brucker2023verifying,brucker2025afpneuralnetworks} & \raggedright 3 & \raggedright line images and digits (TensorFlow); a 9-input example & \raggedright agreement with TensorFlow on test data (all three); same class on small regions (two); closed form on all inputs (one, library) & \raggedright Isabelle kernel\tabularnewline
\raggedright \citet{tomar2026proving} & \raggedright 64 of 100; 24 of 27 & \raggedright tables, simulations, policies, 30 planted rules; 9 sequence tasks & \raggedright programs by language models: same answer on 99\% of the input cube (or within 0.1) for every float32 evaluation, or proven wrong; 24 transformers equal on every input & \raggedright Lean kernel\tabularnewline
\raggedright This set & \raggedright \nProvenMain{} of \nMain{} & \raggedright \nRuleKinds{} rule families, 7 shapes & \raggedright a short program per network; bound of 0.1 to 1\% of the input cube, or a difference of at most 0.1 & \raggedright Lean kernel\tabularnewline
\bottomrule
\end{tabular}
\end{table}

The set (Section~\ref{sec:set}) has \nMain{} networks with $d = 2$ or $3$ inputs in the cube $[-1, 1]^d$, of seven shapes from no hidden
layer to two hidden layers of 100 units, trained on rules from \nRuleKinds{} families from two generators. For \nProvenMain{} of them
(\pctProvenMain\%) a Lean~4 theorem, checked by the kernel, states how closely the network
follows its program (Section~\ref{sec:proofs}). For a network that picks one of several classes, the inputs where its choice
differs from the program's fill at most a stated share of the input cube, between 0.1\% and 1\% (median \boundMedian\%). For a network
with one clipped output, the two differ by at most 0.1 everywhere in the cube. The theorems are about the stored float32
weights themselves, not a rounded copy, both in real arithmetic and for float32 evaluation under a stated rounding model.

The set comes with training, development and test parts drawn from disjoint seed ranges; the programs and proofs of the test part
are withheld. We define four tasks and give baseline scores for them (Section~\ref{sec:tasks}).
They are reading a program from the weights, scored by the share of test networks with a proven program of at most 5 to 80
constants, predicting a network's answers, finding a region planted in a network, and proving the networks our prover could not.
The highest share comes from \bestProvenMethod{}, which gives a proven program within the size of ours for \pctBestProvenRef\% of
\nFrontierDone{} test networks, and one of at most 10 constants for \pctBestProvenTen\%.
The two strongest frontier models drop sharply on the networks with two or three hidden layers (Claude Opus 5.6 from
\pctOpusOneLayer\% with one hidden layer to \pctOpusDeep\%, Gemini 4 Argon from \pctArgonOneLayer\% to \pctArgonDeep\%), while the search with a length limit and the
tuned reader change much less; reading programs from networks with two or three hidden layers is where the problem lies open,
and whether larger output limits change this is itself open (Figure~\ref{fig:sizecut}).
No method finds most planted regions: the fitting search states \pctPlantedStatesA\% of them, all among the larger regions, and our
readers almost none, although a few thousand uniform inputs hit every region; no method reports a region on a twin that has none.
Finally, the proof search leaves \pctFindBoundary\% of its undecided volume in a thin band along the program's class
boundaries, and the rest in small pockets, where the network often does differ from its program (Section~\ref{sec:finding}).

Our contributions are these.
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Proven Networks: \nBindProven{} conventionally trained networks with short programs and kernel-checked bounds, \nProvenMain{}
  of them in the main part (Sections~\ref{sec:set} and~\ref{sec:proofs}).
\item Four tasks with a withheld test part, with baseline scores (Section~\ref{sec:tasks}).
\item Where a network may still differ from its program: the proof search shows where, the proofs certify the total, and a
  sample of kernel checks supports the location (Section~\ref{sec:finding}).
\end{itemize}

\section{The set}\label{sec:set}

Each entry of the set is a small, conventionally trained neural network and a short program; each proven entry also has a proof
that relates the two.
The set has \nMain{} networks with $d = 2$ or 3 inputs, a hard part of \nHard{} networks with $d = 4$ and a planted part of
\nPlantedNets{} networks, \nAllEntries{} entries in total; the \nBindProven{} proven ones, Proven Networks, are \nProvenMain{} in the main part, \nProvenHard{} in
the hard part and \nProvenPlanted{} in the planted part.

\begin{figure}[t]
\centering
\input{figures/fig_example}
\caption{\exampleCaption}
\label{fig:example}
\end{figure}

\paragraph{Networks.}
Every network is a fully connected ReLU network: each layer multiplies its input by a matrix of weights and adds a vector of
biases, and every layer but the last then replaces each negative number by zero.
The weights and biases are stored as 32-bit floating-point numbers (float32), the usual format of training code.
A network reads $d = 2$ or $d = 3$ numbers, each between $-1$ and $1$.
The set of all inputs, $[-1,1]^d$, is called the input cube (a square for $d = 2$), and the word box is kept for the smaller
boxes of the proofs.
There are seven shapes, named by their hidden layers: none, one layer of 4, 8 or 16 units, two layers of 32 units (written 32-32),
three of 24 (24-24-24) and two of 100 (100-100).
An argmax network has one output per class, for 2 to 6 classes, and answers with the class whose output is largest; a value
network has one output, and its answer is that output clipped to $[-1,1]$.
Of the \nMain{} entries with $d = 2$ and 3, \nValueMain{} (\pctValueMain\%) are value networks.

\paragraph{Training and programs.}
Every network was trained with the Adam optimizer on the labels of a rule drawn at random, at 8,000 uniform points of the cube for
$d = 2$ and 12,000 for $d = 3$.
Two generators made the networks, from rules of \nRuleKinds{} families (Table~\ref{tab:rules}).
For the rule generator (\nRuleGenMain{} entries) the program is the rule itself, written in Python, and a network is kept only if
it agrees with its rule on at least 99\% of 100,000 uniform points (argmax) or comes within 0.1 of it at all of them (value).
For the fitting generator (\nFitGenMain{} entries) the program is fitted and refined against the trained network, not against the
rule.
A program is one Python function of at most 50 lines and 80 numeric constants, in the program format of an earlier benchmark
\citep{tomar2026proving}; its size is the number of its numeric constants, as that format counts them (indices into $x$, 0 and
1 are not counted), and the entry's own program is called its reference program. The median program has \progConstMedian{} constants and \progLinesMedian{} lines.
Before an entry enters the set, its program must pass that benchmark's sampled check: at 400,000 points, a one-sided 99.9\%
Clopper--Pearson bound on the share of points where network and program disagree may not exceed 1\% (argmax), and no error found
by a search may exceed 0.1 (value).
The median argmax program disagrees with its network at \sampledMedian\% of the sampled points.

\paragraph{An entry.}
An entry holds the network (a safetensors file), the program (a Python file), the proof (one Lean file, with the boxes its
search left undecided for an argmax entry) and a card (a JSON file with the entry's make-up, training record, sampled check and
proof record).
A manifest lists the sha256 checksum of every file.
Entries whose proof failed are released as tested, not proven, with the reason.
Figure~\ref{fig:example} shows one entry.

\paragraph{Splits.}
The training, development and test splits come from disjoint ranges of seeds, and every random choice behind an entry follows from
its seed; the generators and the seed scheme are public, so anyone can draw fresh networks.
The first \nPilot{} training entries were made and proven end to end as a pilot with smaller budgets (Appendix~\ref{app:set}), and
the next \nStageOne{} (stage~1) started the large run, which attempted the rest.
Every candidate was screened for near-duplicates (for argmax networks, agreement at 97\% or more of 20,000
fixed points; Appendix~\ref{app:set} gives the criterion for value networks), against \nRefAll{} networks of an earlier benchmark and of the author's earlier experiments, and between the
splits.
The test split is released without its programs and proofs, and its seeds start at secret offsets, so the test networks cannot be
made again from the public seed scheme alone (Section~\ref{sec:limits} says what a search of the seed range could do).
A planted part holds \nPlantedPairs{} pairs of a network with one small planted region, where its answer is a class different from the one
around it, and its twin without the region; a region covers 0.1\% to 1\% of the cube.
A hard part holds \nHard{} networks with $d = 4$; the prover's failures on them feed the proving task of
Section~\ref{sec:tasks}.

\section{The proofs}\label{sec:proofs}

Every proven entry comes with a theorem about its network and its program, checked by the kernel of the proof assistant Lean~4
\citep{demoura2021lean4} with Mathlib, Lean's library of mathematics \citep{mathlib2020}.
A proof assistant is a program in which statements and their proofs are written in a formal language; its kernel, a small trusted
core, checks every step of every proof.

\paragraph{What is proven.}
Say that the network $N$ picks class $k$ at an input $x$ if output $k$ is strictly larger than every other output; a tie counts as
not picking.
For an argmax entry, the theorem states that the inputs at which the network does not pick the program's class fill at most a
stated share $\beta$ of the input cube:
\begin{equation}\label{eq:argmax}
  \operatorname{vol}\bigl\{\, x \in [-1,1]^d : N \text{ does not pick } P(x) \text{ at } x \,\bigr\}
  \;\le\; \beta \cdot \operatorname{vol}\bigl([-1,1]^d\bigr),
\end{equation}
where $P(x)$ is the program's answer, $\operatorname{vol}$ is ordinary volume (Lebesgue measure), and $\beta$ is 0.1\%, 0.2\%, 0.3\%,
0.5\% or 1\%, as stated on the card.
For a value entry, the theorem states that program and clipped network differ by at most 0.1, 5\% of the output range, everywhere in
the cube:
\begin{equation}\label{eq:value}
  \bigl|\, P(x) - \max\bigl(-1, \min(1, N(x))\bigr) \,\bigr| \;\le\; 0.1
  \qquad \text{for every } x \in [-1,1]^d .
\end{equation}
Each proof file states its theorem in two forms.
The theorem \texttt{main\_exact} is Equation~\eqref{eq:argmax} or~\eqref{eq:value} for the network computed in real arithmetic
from the stored float32 weights themselves, not a rounded copy.
The theorem \texttt{main} is stronger: it also allows every input within $2^{-23}$ of $x$ in each coordinate, and every result of
evaluating the network in float32 arithmetic under a rounding model in which every product and every sum may be off by a relative
error of $2^{-23}$ plus an absolute error of $2^{-100}$, the terms of a sum may be added in any order, and a product may be exact, as in a fused
multiply-add; overflow is not modelled.
A recorded run found float32 evaluation within this model on \nRuleTwelveNets{} networks, and no network of the set can overflow.

A floating-point search splits the input cube into a tree of dyadic boxes.
The Lean kernel evaluates every leaf in integer arithmetic, with an affine enclosure of the network (an affine form plus a radius for every quantity)
that covers input rounding and every float32 evaluation order, followed by the program's condition.
For each leaf it obtains an upper bound on the share where the network may fail to pick the program's class (zero where the leaf
is decided, rounded up to $2^{-20}$), and it checks that these shares add up to at most the stated bound.
The theorem bounds the total volume of such inputs; it does not say where they lie.
An argmax entry lists the boxes the proof search left undecided, each with the share the search left undecided; the search decided
every other leaf, and the proof certifies only the total.
In a sample of \nLeafProofs{} faster-than-median proofs, separate kernel checks gave every one of the \nLeafDecided{} leaves the search had decided a
share of zero; the released theorems still state only the total.
A proven argmax entry lists a median of \undecMedian{} such boxes, whose undecided parts make up a median of \givenUpMedian\% of
the cube.

\paragraph{What is trusted.}
For every proof, Lean's \texttt{\#print axioms}, which lists the axioms a theorem rests on, shows for both theorems only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}, the three axioms on which Lean's standard library and Mathlib rest, so no proof contains an unproven step.
The proofs were made by the prover of \citet{tomar2026proving}, unchanged but for its budgets.
Its floating-point search is not trusted: the kernel checks every box again in integer arithmetic, by kernel evaluation and never by
compiled code, and \texttt{leanchecker}, a separate checker, then replays every compiled module in a fresh kernel.
Of the \nProvenCards{} proven entries with $d = 2$ and 3 whose cards carry their proof, \nAxiomsOk{} record only these three axioms
and a successful replay.
That the network and the program in a proof are the entry's files is not a Lean statement.
The check command, which checks one entry, first recomputes both from the entry's files and compares them with the proof (its
binding step); all \nBindPassed{} proven entries pass that step.
Table~\ref{tab:hyp} lists every hypothesis of the theorems and what meets it.
One command checks an entry on a standard machine; a check of a proof of median size took a median of \cleanMedian{} seconds
(Appendix~\ref{app:proofs} gives the longest).

\begin{figure}[t]
\centering
\includegraphics{figures/fig_shapes.pdf}
\caption{The share of entries proven, by shape: $d = 2$ and $d = 3$ over all splits, and the hard part with $d = 4$.\figShapesNote}
\label{fig:shapes}
\end{figure}

\paragraph{Results.}
Of the \nAttMain{} attempted entries with $d = 2$ and 3, all splits included, \nProvenMain{} are proven, \pctProvenMain\%\finNoteMain%
\openNoteMain; the plan asked for at least 10,000 proven entries and at least 90\% of the attempts.
At $d = 2$ the share is \pctProvenDTwo\%, at $d = 3$ \pctProvenDThree\%, lower in the larger shapes, with the lowest in the cell
\cellLowest{} (Figure~\ref{fig:shapes}).
Of the \nAttHard{} entries with $d = 4$, \nProvenHard{} are proven, \pctProvenHard\%\finNoteHard\openNoteHard.
The prover either proves the claim or gives up; it never refutes a program, so a failure says only that the budget did not suffice or that
Lean did not confirm a box the floating-point search had accepted.
The median proven bound of the argmax entries is \boundMedian\% of the cube, and \pctBoundLeThreeTenths\% are at 0.3\% or below.
What holds the median is the 1.5$\times$ floor, not the prover: the prover may try no bound below 1.5 times the entry's sampled disagreement,
and the median of that lowest allowed bound is \lowTargetMedian\%.
All \nValueProvenMain{} proven value entries hold at the tolerance 0.1.

\paragraph{Cost.}
Proving every part of the set, the test parts included, took \cpuHoursAll{} CPU-hours, and the prover machines cost
\$\MachineDollars{} in total (Appendix~\ref{app:proofs} breaks the cost down).
A finished entry with $d = 2$ or 3 took a median of \cpuMedianMain{} CPU-seconds, all attempts included, and entries with $d = 3$
took \pctCpuDThree\% of the CPU time of the entries with $d = 2$ and 3.

\section{Tasks and baselines}\label{sec:tasks}

The set supports four tasks.
For each, this section states what is asked, how it is scored, and the baseline scores: for the first two tasks on the
test split, whose programs and proofs are withheld, for the third on the planted test pairs, and for proving on the hard part and
the entries that were not proven.
We fixed the methods, their budgets and the scores in plans written before any method ran on the test networks, except for the
stopped planted run of two frontier models, planned after the test part was scored (Section~\ref{sec:planted}).
The scores of the first two tasks count only the proven test entries, \nBaseEntries{} of the \nTest{} attempted.

\subsection{Weights to program}

\paragraph{The task and its score.}
Given the weights of a network, write a program in the format of Section~\ref{sec:set} that describes the network.
A single share of programs that pass would reward length, while the point of a program is to be short.
The score is therefore a curve: the share of the proven test entries for which the method's program is proven, with the theorem,
prover, budgets and checks of Section~\ref{sec:proofs}, and has at most 5, 10, 20, 40 or 80 constants.
We also report the shares within the size of the entry's reference program (Section~\ref{sec:set}) and within twice that size.
A program counts as proven when the prover proves for it the same theorem as for the entry, at a bound of at most 1\% (argmax)
or a tolerance of 0.1 (value).
The reference program shows that a program of that size exists; what is open is a method that finds a short program from the
weights and gets it proven.

\paragraph{Methods.}
(a)~\emph{Fitting search}: programs of a few fixed families, polynomial forms and small decision trees, fitted to the network's
answers at sample points, with 60 CPU-seconds of one core per network.
(b)~\emph{Search with a length limit}: from the same run, the best candidate within each limit of 5 to 80 constants.
(c)~\emph{The trained reader}: a language model with 9 billion parameters (Qwen3.5-9B with LoRA adapters) that receives the
network through a learned encoder and writes one program (fine-tuned on 300,000 networks from seed ranges disjoint from the set's).
(d)~\emph{The reader with tuned constants}: the program of (c) with only its numeric constants tuned against the network, for 60
CPU-seconds.
(e)~\emph{Frontier models}: Claude Opus 5.6, Gemini 4 Argon, DeepSeek V4.1 Flash 1017 and Claude Sonnet 5.6 each read the weights
once, as text, with no tools and no feedback, with the prompt of the earlier benchmark that gives the weights as text (its condition~A) \citep{tomar2026proving}, through one API client,
and at most 64,000 output tokens (32,000 for DeepSeek V4.1 Flash 1017).
They read \nFrontierNets{} test networks, drawn with seed 0 and stratified by shape and $d$.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Weights to program: the share of test networks (\%) with a proven program of at most 5 to 80 constants, or within the reference size (ref.) or twice it. Top: (a) to (d) on all 1,038 proven test entries; bottom: the frontier models, one reading each, and (a) to (d), on the 160 networks that all four read. (b) has one program per limit, so its share can fall as the limit rises; in its reference columns its shortest proven program counts.}
\label{tab:methods}
\begin{tabular}{lrrrrrrr}
\toprule
Method & $\le 5$ & $\le 10$ & $\le 20$ & $\le 40$ & $\le 80$ & $\le$ ref. & $\le 2\times$ref. \\
\midrule
\multicolumn{8}{@{}l}{\emph{All 1,038 proven test entries}} \\
(a) fitting search & 1.9 & 23.8 & 30.3 & 34.5 & 38.3 & 16.2 & 25.8 \\
(b) search, length limit & 11.2 & 51.3 & 68.9 & 59.2 & 38.3 & 36.3 & 65.3 \\
(c) trained reader & 4.4 & 5.9 & 5.9 & 5.9 & 5.9 & 4.8 & 5.9 \\
(d) reader, tuned constants & 14.2 & 39.2 & 66.2 & 68.2 & 68.2 & 41.2 & 66.6 \\
\midrule
\multicolumn{8}{@{}l}{\emph{The 160 networks read by all four frontier models}} \\
Claude Opus 5.6 & 26.9 & 51.9 & 65.0 & 70.0 & 72.5 & 57.5 & 66.3 \\
Gemini 4 Argon & 20.6 & 46.9 & 58.8 & 60.0 & 60.0 & 50.6 & 56.9 \\
DeepSeek V4.1 Flash 1017 & 1.3 & 3.8 & 21.9 & 34.4 & 45.6 & 1.3 & 20.6 \\
Claude Sonnet 5.6 & 9.4 & 20.0 & 36.3 & 47.5 & 60.0 & 18.1 & 32.5 \\
(a) fitting search & 2.5 & 23.8 & 28.8 & 32.5 & 35.6 & 20.0 & 29.4 \\
(b) search, length limit & 7.5 & 51.9 & 66.3 & 58.8 & 35.6 & 38.1 & 63.8 \\
(c) trained reader & 3.1 & 3.8 & 3.8 & 3.8 & 3.8 & 3.1 & 3.8 \\
(d) reader, tuned constants & 10.0 & 34.4 & 63.8 & 65.6 & 65.6 & 35.6 & 62.5 \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics{figures/fig_length.pdf}
\caption{The length curve of weights to program on the \nBaseEntries{} proven test entries: the share of entries whose program has
at most the given number of constants and is \lengthCurveWhat.
Method (b) has one program per limit; its point at 80 constants lies on that of (a).}
\label{fig:length}
\end{figure}

\paragraph{Results.}
Table~\ref{tab:methods} and Figure~\ref{fig:length} give the proven shares.
The fitting search is proven on \pctProvenAEighty\% of the entries with at most 80 constants, on \pctProvenATwenty\% with at most
20 and on \pctProvenAFive\% with at most 5; searching under a length limit finds short programs more often, \pctProvenBTwenty\% with
at most 20 constants.
A reader trained on such networks writes programs of the right form with the wrong numbers: in one reply it passes the sampled check
on \pctPassC\% of the test networks, and tuning only its constants raises its proven share at 20 constants from \pctProvenCTwenty\% to \pctProvenDTwenty\%.
For the search with a length limit, the proven share falls from \pctProvenBTwenty\% at 20 constants to \pctProvenBEighty\% at 80,
because its longer programs fail in the prover.
The prover fails on many long programs, because it reaches a budget limit or because Lean rejects a box that the search had
accepted, so the proven shares understate the methods that write them; the shares that pass the
sampled check stand beside them in Appendix~\ref{app:tasks}.
The headline score is the share within the reference size, which the plan reports beside the length curve
(Table~\ref{tab:methods}); the highest comes from \bestProvenMethod, which gives a proven program within that size for
\pctBestProvenRef\% of the \nFrontierDone{} networks, and one of at most 10 constants for \pctBestProvenTen\%.
Its lead over Gemini 4 Argon is not significant: on these networks, \nDiscordOpusArgon{} have a proven program within the
reference size from only one of the two (exact McNemar test, $p = \pMcNemarOpusArgon$).
Its lead over the search with a length limit is significant (\nDiscordOpusSearch, $p = \pMcNemarOpusSearch$), and at 80 constants
it leads Gemini 4 Argon by \nDiscordOpusArgonAny{} ($p \pMcNemarOpusArgonAny$).
Split by generator, (a) gives a proven program within the reference size for \pctProvenARefRuleGen\% of the rule generator's
test entries and \pctProvenARefFitGen\% of the fitting generator's (Appendix~\ref{app:tasks}).
On the frontier models' networks, the search with a length limit gives a proven program within the reference size for \pctSearchProvenRefFr\%,
the tuned reader for \pctReaderProvenRefFr\% and the fitting search for \pctFitProvenRefFr\%.

\paragraph{By size.}
Figure~\ref{fig:sizecut} cuts the proven share within the reference size by shape (not preregistered).
Claude Opus 5.6 reaches \pctOpusBestShape\% for one shape but only \pctOpusWorstShape\% for the largest, and on the networks with
two or three hidden layers most misses of Gemini 4 Argon and DeepSeek V4.1 Flash 1017 are attempts cut off at the output limit.

\subsection{Weights to answer}

Given the weights of a network and an input, give the network's answer.
The plan does not forbid running the network forward, which answers trivially; the task is meant for methods that read the weights
without running them.
The score is the share of points where the answer is the network's class (argmax) or within 0.1 of its value, at \readoutPoints{}
uniform points per proven test network.
The baseline is the read-out of the encoder that the reader started from, a network encoder trained to predict a network's answer
(class or clipped value) at given points from its weights; it gives the class of an argmax network at \pctReadoutArgmax\% of the points on average, against
\pctReadoutArgmaxBase\% for each network's most common class, and comes within 0.1 of a value network's answer at \pctReadoutValue\%
of the points, against \pctReadoutValueBase\% for the network's mean answer as a constant.
It is right at most points but not at the precision that a program must reach.

\subsection{Find the planted region}\label{sec:planted}

Given the weights of one network alone, with no twin and no hint whether a region is planted, write a program.
On a planted network the program states the region when its recall inside the region is at least 0.5, its agreement outside the
region at least 0.95 and its precision near the region (within four times its size) at least 0.5; it touches the region when the recall is at least 0.1.
On a twin, the program gives a false region when it answers with the planted region's class on at least half of the points inside
the planted network's region.
A pair counts only if both of its networks are proven: \nPlantedTaskPairs{} of the \nPlantedPairsTest{} test pairs.
Because a region covers at most 1\% of the input cube, a program that leaves the region out can still pass the sampled check and be
proven at 1\%; this task scores the region itself.

No method finds most planted regions.
The fitting search states \nPlantedStatesA{} of the \nPlantedTaskPairs{} regions (\pctPlantedStatesA\%, 95\% interval
\ciPlantedStatesA\%), all of them in the larger half of the volumes; our readers state \nPlantedStatesD{} (tuned constants) and
\nPlantedStatesC{} (Table~\ref{tab:planted}).
No method reports a region on a twin that has none (\nPlantedFalseA, \nPlantedFalseC{} and \nPlantedFalseD{} false regions).
A few thousand random inputs hit every region (a uniform draw of 4,096 points \plantedMissLargeKPhrase{}, and the sampled check's
own 400,000 points put an expected \plantedCheckPointsMin{} points or more inside each), yet the methods that write one short
program leave most such regions out.

\paragraph{A stopped run of two frontier models.}
After the test part was scored, we ran Claude Opus 5.6 and Gemini 4 Argon on the planted test pairs under a plan fixed before the
first call, one attempt per network, with the prompt, API client, settings and output limits of the test part; nothing in the prompt
hints at a planted region.
Our stopping policy ends a run after three refusals with the same stop reason from one
model's safety filter, with no second try and no other
wording.
The run stopped after \nPlantedFrRefusals{} refusals by Claude Opus 5.6, all on planted networks with two hidden layers of 100
units; no twin was refused, and Gemini 4 Argon refused nothing.
The API client's log records only the reason an attempt stopped, so why the filter refused is not known.
No request was sent again, and the run did not go on with the other model alone.
By then \nPlantedFrStarted{} of the \nPlantedFrOrder{} networks, the two networks of \nPlantedFrPairs{} pairs, had been started;
with the attempts in flight allowed to finish, both models read all \nPlantedFrStarted.
In the \nPlantedFrPairs{} pairs started before the stop (\nPlantedFrAfterStop{} of their \nPlantedFrAttempts{}
attempts finished after it), Claude Opus 5.6 stated \nPlantedFrOpusStates{} regions (95\% interval
\ciPlantedFrOpusStates\%) and Gemini 4 Argon \nPlantedFrArgonStates{} (\ciPlantedFrArgonStates\%), with \nPlantedFrOpusFalse{} and
\nPlantedFrArgonFalse{} false regions on the twins.
Of their attempts, \nPlantedFrOpusCut{} and \nPlantedFrArgonCut{} were cut off at the output limit without a program, and
\nPlantedFrOpusPassed{} and \nPlantedFrArgonPassed{} programs passed the sampled check.
Of the passing programs on planted networks, the prover proved \nPlantedFrOpusProven{} of the \nPlantedFrOpusToProver{} of Claude
Opus 5.6 and \nPlantedFrArgonProven{} of the \nPlantedFrArgonToProver{} of Gemini 4 Argon; the translator (the
prover's step that turns a Python program into Lean) refused the other \nPlantedFrTranslationRefused.
A program that leaves a region out disagrees with its network on at least 0.9 times the region's volume, since every planted
network gives the region's class on at least 90\% of 5,000 uniform points inside it (a keep criterion); so a program proven at a
smaller bound must catch part of its region.
One program of Claude Opus 5.6 is proven at such a bound, and the region it states is that region: the proven program and its
scored region agree.
So a strong model can state such a region in one attempt, as Claude Opus 5.6 did in \nPlantedFrOpusStates{} of the
\nPlantedFrPairs{} pairs started before the stop; how often it does so, the stopped run cannot say, and the question stays open.

\subsection{Prove it}

Given a network and its program, prove the theorem of Section~\ref{sec:proofs} at a bound of at most 1\% (argmax) or at the card's
tolerance (value), with only the three standard axioms and a replay by \texttt{leanchecker}.
The pool is the hard part's \nAttHard{} networks with $d = 4$ and the \nProveItNotProven{} entries with $d = 2$ and 3 outside the
test splits that were tested but not proven, the planted part's included: \nProveItPool{} entries in total, and the score counts those proven.
The baseline score is that of the large run's prover under its budgets: it proved
\nProvenHard{} of the hard part's \nAttHard{} networks (\pctProvenHard\%\finNoteHard).
Of the pool's other \nProveItNotProven{} entries, those with $d = 2$ and 3 that were tested but not proven, it proved none.
These are the entries the prover failed on, except the pilot's \nPilotNotProven, which failed under the pilot's smaller budgets;
a calibration run with the large run's budgets proved \nPilotTestAProven{} of them.

\section{What the set can show}\label{sec:finding}
Where may a trained network still differ from its program? The proof search shows where: each proof comes with the boxes its
search left undecided, each with a stated share (Section~\ref{sec:proofs}). The Lean proof certifies only their total (at most
the bound), not their location, and a sample of kernel checks supports the location. We asked where these boxes lie, with measures and three statements fixed on the pilot alone
and then checked on the training entries after the pilot (stage~1 and the rest) and on the development split: \nFindEntries{}
proven networks that pick a class, none left out. The test split, the hard part and the planted part were not used. We froze the plan
before computing anything beyond the pilot.

\paragraph{Measures.} A listed box is a \emph{boundary} box if the program's class changes on a grid of three points per input and
16 uniform points of the box enlarged by its own width on every side, and a \emph{pocket} otherwise. The \emph{band width} is the
undecided volume divided by the length ($d=2$) or area ($d=3$) of the program's class boundaries. In each checked pocket, 256
uniform points compare the network's class with the program's.

\paragraph{Statements.} (S1) At least 95\% of the undecided volume lies in boundary boxes, pooled and for each of $d=2$ and
$d=3$. (S2) The median band width is at most 0.01 (0.5\% of the cube's side) for every shape. (S3) Pockets hold at most 5\% of the
pooled undecided volume, and the network differs in at least half of the checked pockets. All three hold; the second part of S3
holds with both $d$ pooled but not at $d=3$ alone (\pctFindIslandRealDThree\%), as on the pilot (\pctFindPilotIslandRealDThree\% at $d=3$, \pctFindPilotIslandReal\% pooled).
S1 follows largely from construction: a program agrees with its network on at least 99\% of the points, and a box that straddles
a class boundary cannot be decided, so undecided volume along the program's boundaries is expected. The content lies in the
band's width, at the search's resolution, and in the pockets, where the network often does differ.

\paragraph{Result.} \pctFindBoundary\% of the volume the proof search leaves undecided lies in boundary boxes
(\pctFindBoundaryDTwo\% at $d=2$, \pctFindBoundaryDThree\% at $d=3$; \pctFindPilotBoundary\% on the pilot). The band is thin: its
median width over the networks is \findBandMedian{} on an input cube of side 2, or \pctFindBandSide\% of the side (10\% to 90\%:
\findBandTen{} to \findBandNinety), and in no shape is the median wider than \findBandMaxShape. Pockets occur in at least
\pctFindIslandEntries\% of the networks (a lower bound, since only 1,000 boxes were examined in longer lists) but hold only \pctFindIslands\% of the undecided volume. In \pctFindIslandReal\% of the
\nFindIslandChecked{} checked pockets (at most 200 per network) the network gives another class than the program on at least one
of the 256 points (\pctFindIslandRealDTwo\% at $d=2$), so most of the checked pockets are real: small regions that the network has
and its program does not.

\paragraph{Reading.} The proof search of the \nFindEntries{} networks checked leaves its undecided volume in a band along the program's
class boundaries, typically thin, and in small pockets. A sample of \nLeafProofs{} proofs supports the search's location of this volume (Section~\ref{sec:proofs}), without showing it for
every proof. The band's width reflects how finely the search cut the boxes, not the network alone. Most checked pockets (\pctFindIslandReal\%; \pctFindIslandRealDThree\% at $d=3$) are where the network has a boundary that the
program lacks. Like the regions planted in Section~\ref{sec:tasks}, they are small
enough that a short program can leave them out and still be proven at 1\%.

\section{Limits}\label{sec:limits}
\paragraph{Small networks on rules we chose.} Every network is fully connected, has at most three hidden layers and at most 100 units in a layer, and
reads two or three inputs; a part with four inputs is released apart. Nothing here is a natural network: the rules come from our
two generators, and nothing shows that a method that does well on the set will do well on larger networks or other data. In an
exploratory check on the \nAcasNets{} public aircraft collision-avoidance networks, the encoder's read-out did not carry over
(Appendix~\ref{app:tasks}).

\paragraph{What the theorems say, and what they do not.} The theorems bound how much the network and the program differ; they do
not say that the two are equal, and ties count as a difference. They cover real arithmetic and float32 evaluation under the rounding
model of Section~\ref{sec:proofs}, without overflow and without lower precisions such as float16 or TF32, and nothing outside the cube; the
recorded float32 check covers \nRuleTwelveNets{} networks on one processor with one build of the linear-algebra library. The
listed boxes are the boxes the proof search left undecided; the proof certifies only their total share, not where the
undecided inputs lie, and Section~\ref{sec:finding} classifies them with samples, not proofs.

\paragraph{The proven part may be the easier part.} The set holds the networks our prover could handle within its budgets; the
others, released as tested but not proven, are the material of the proving task. Where the prover
failed most (three inputs and the larger shapes, Section~\ref{sec:proofs}), the proven networks may differ from typical ones.

\paragraph{One program among many.} The program of an entry is ours: for \pctRuleGenMain\% of the entries the rule the network
was trained on, kept only if the network agreed with it on at least 99\% of 100,000 uniform points (argmax) or came within
0.1 of it at all of them (value), and for the rest a program
fitted until the sampled check passed. Reading the first kind means recovering a rule that the network follows closely by
construction, not a function that training found on its own. Other programs may describe a network as well, and the tasks
score any proven program.

\paragraph{The test part can be rebuilt by search.} The generators, their seed scheme and the test split's seed range are
public; only the two offsets at which the test seeds start are secret, drawn from 40 million positions for one generator and
681,250 for the other, and the planted test pairs have none. A search could rebuild the rules behind the test networks, and such
scores would not measure reading; a fresh test set with seeds of your own avoids this.

\paragraph{Baseline scores are single runs.} Each method ran once, with fixed seeds where it takes one (the frontier calls send none;
their networks were drawn with seed 0) and fixed output limits. The frontier models' drop on the networks with two or three hidden
layers comes with attempts cut off at the output limit; whether a larger limit, or a prompt that asks for the program alone,
changes it is open.

\paragraph{The planted part is smaller than planned.} Networks with one hidden layer of 8 or 16 units at three inputs seldom
carried their rule and a planted region together, so those cells are nearly empty, and the planted task is scored on few pairs.

\paragraph{Competing interests.} The AI tools used for this work come from one of the developers whose models are compared here. Every
method is scored by the same sampled check and prover, on networks drawn by fixed seeds, under plans fixed before any method ran on the test networks (except the stopped planted
run); the prompts, the API client and the scores are released.

\paragraph{Data and code.}
Proven Networks has the DOI 10.5281/zenodo.25858387, and the code is at \url{https://github.com/tejasvi/proven-networks}.
The test part's programs and proofs are withheld so that published scores stay comparable, and no service scores methods on it.
Its networks and program sizes are public, so anyone can score the length curve on it with the released check and prover; the
planted task needs a fresh planted set, since the withheld part hides which networks are planted.

\paragraph{Acknowledgements.}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{plainnat}
\bibliography{refs}

\appendix

\section{Related work}\label{app:related}

A few recent works prove statements about trained networks with a proof assistant, and they come closest to this set. A Lean
development studies six one-layer attention-only transformers trained to output the largest of their input tokens. It proves
which families of inputs they answer correctly and which they fail, for five of them at every input length, with exact
thresholds and lower bounds on accuracy; the theorems are about copies of the weights rounded to multiples of $2^{-10}$
\citep{dsouza2026guaranteed}. A public repository proves in Lean, about integer versions of the weights, that three trained
networks compute their task on the whole domain: a transformer and a two-layer network that add modulo 113 on all 12,769 inputs,
and a recurrent network that adds binary numbers of any length. It also holds a sweep of 126 trained networks for modular
addition, each proven right on every input pair or wrong on exactly the pairs it lists \citep{lince2026trainednetwork}. A
bracket-matching circuit has been proven in Lean to meet its specification at every length; its agreement with two trained
networks was certified on all their inputs, of lengths 10 and 16, outside the proof assistant \citep{naughton2026verifiedcircuits}.
An Isabelle formalization of feed-forward networks appears in a 2023 paper and a later library. Together they cover three small
classifiers imported from TensorFlow: a $2 \times 2$ line classifier and a $5 \times 7$ digit classifier, both trained with
TensorFlow in the paper, and a 9-input example in the library. They prove agreement with TensorFlow on test data for all three,
an unchanged class on small regions of inputs for two (boxes of line images, one-pixel changes of a digit), and, in the library,
a closed form of the line classifier on all inputs \citep{brucker2023verifying,brucker2025afpneuralnetworks}. Our earlier work turned programs written by language models
into theorems about 100 small trained feed-forward networks and 27 one-layer transformers \citep{tomar2026proving}. In its
planned runs, a program was proven to meet its target for 64 of the 100, for every float32 evaluation; for a classifier the
target is the network's answer on 99\% of the input cube. There, 24 of the transformers were proven equal to their programs on
every input, and other programs were proven wrong. Two of these works state exactly what a network computes on every input of
a finite domain, which our theorems do not: 126 networks of one task \citep{lince2026trainednetwork} and 24 small transformers
\citep{tomar2026proving}. None of them is a large collection: the largest group of networks with short programs of their own
and proofs is the 64 of our earlier work. Table~\ref{tab:near} sets them side by side.

\section{The set in detail}\label{app:set}

\begin{table}[tb]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{The parts of the set. Entries are attempted entries; an entry of the planted part is one network (a planted network or its twin). Proven counts the entries with a kernel-checked theorem.}
\label{tab:splits}
\begin{tabular}{lrrrrrr}
\toprule
Part & Entries & Value & $d=2$ & $d=3$ & $d=4$ & Proven \\
\midrule
Training: pilot part & 500 & 65 & 254 & 246 & 0 & 456 \\
Training: stage 1 & 1,000 & 130 & 600 & 400 & 0 & 956 \\
Training: rest & 7,600 & 988 & 4,561 & 3,039 & 0 & 7,315 \\
Development & 1,075 & 140 & 645 & 430 & 0 & 1,033 \\
Test (programs and proofs withheld) & 1,075 & 140 & 645 & 430 & 0 & 1,038 \\
Hard part ($d=4$) & 1,000 & 130 & 0 & 0 & 1,000 & 515 \\
Planted part: training & 1,322 & 0 & 776 & 546 & 0 & 1,242 \\
Planted part: development & 166 & 0 & 96 & 70 & 0 & 146 \\
Planted part: test (withheld) & 166 & 0 & 100 & 66 & 0 & 153 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Training}

Every network was trained with the Adam optimizer on the labels of a rule drawn at random.
The training points are drawn uniformly from the input cube: 8,000 points for $d = 2$ and 12,000 for $d = 3$.
Two generators made the networks, called the rule generator and the fitting generator below.
They differ in the rule families, in how a network is trained and in how its program is found.
Table~\ref{tab:rules} lists the \nRuleKinds{} rule families.
Of the \nMain{} entries with $d = 2$ and 3, \nRuleGenMain{} come from the rule generator and \nFitGenMain{} from the fitting
generator.

\emph{The rule generator} draws a rule of one of six families: half-plane cascades, polygons and polytopes, linear pieces, rules with
square terms, clipped linear forms, and the largest or smallest of a few linear forms.
The rule labels the training points, and the rule itself, written in Python, is the network's program.
Networks of one shape, input dimension, output kind and class count are trained side by side, in batches of 64.
Training takes 3,000 steps of 512 points each, drawn with replacement from the training points.
The learning rate falls to zero along a cosine curve; it starts at 0.3 without a hidden layer, at 0.1 for 4 and 8 units, at 0.03
for 16, 32-32 and 24-24-24 units and at 0.01 for 100-100.
Argmax networks minimise the cross-entropy.
Value networks minimise the mean of $e^2 + 3e^4$, where $e$ is the error; where the rule's value is clipped, the network's clipped
output is compared.
A network is kept only if it agrees with its rule on at least 99\% of 100,000 uniform points (argmax), or if its clipped output is
within 0.1 of the rule's value at all of them (value; 0.1 is 5\% of the output range).
The median kept argmax network of this generator agrees with its rule on \ruleAgreeMedian\% of these points.

\emph{The fitting generator} draws a rule of one of five other families: smooth formulas, synthetic control policies and synthetic
tables for argmax networks, and smooth formulas and saturated feedback for value networks.
Each network is trained alone, with mini-batches of 256 points and a learning rate of 0.003 that follows a cosine curve over at most
400 passes through the training points (epochs).
Training stops when the training accuracy reaches 99.6\% (argmax), or when the largest error on 5,000 held-out points falls below
0.032 (value); both are checked every 5 epochs.
The median network of this generator trained for \fitEpochsMedian{} epochs (\fitStepsMedian{} steps); the range is \fitEpochsMin{}
to \fitEpochsMax{} epochs.
A network is kept only if its training accuracy is at least 99.5\% (argmax; median \fitAccMedian\%), or if its largest held-out error
is below 0.04 (value).
Its program is then found against the trained network, not against the rule.
For policies, tables and feedback, the rule's own constants are refined.
For smooth formulas, a program is first fitted and then refined: an argmax of quadratic forms, fitted by multinomial logistic
regression on the inputs, their squares and their products, or a clipped quadratic, fitted by least squares.
Refining is a search over one constant at a time on a grid of two decimals, at most 700 trials, scored on 50,000 uniform points
labelled by the network.
The program is kept only if it agrees with the network on at least 99.2\% of 100,000 such points (argmax), or if its largest error
there is at most 0.085 (value).
This generator makes only the shapes \fitGenShapes.

Both generators draw a new rule, up to 60 times, until every class covers at least 4\% of the cube, or, for a value rule, until the
value varies (standard deviation at least 0.2) and is clipped on at most 60\% of the cube; both are measured at 20,000 uniform points.
The cards of the training and development splits record the generator, the seed and the checksums of the generator's code.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{The eleven rule families. Gen.: R, the rule generator (the program is the planted rule); F, the fitting generator (the program is fitted or refined against the trained network). Counts are attempted entries with $d=2$ and 3 (all splits) and of the hard part.}
\label{tab:rules}
\begin{tabular}{lllp{6.2cm}rr}
\toprule
Rule family & Gen. & Output & What the rule is & $d=2,3$ & $d=4$ \\
\midrule
half-plane cascades & R & argmax & tests of linear forms against thresholds, in order; the first test that holds gives the class & 2,071 & 209 \\
polytopes & R & argmax & some classes are polygons or polytopes of 3 to 6 faces, the rest half-planes & 1,654 & 149 \\
linear pieces & R & argmax & the class whose linear form is largest (some forms with one square term) & 2,485 & 220 \\
square terms & R & argmax & tests as in a cascade, among them discs, ellipses and parabolas & 1,210 & 122 \\
clipped forms & R & value & a linear form, some with square or product terms, clipped to $[-1,1]$ & 732 & 77 \\
max and min forms & R & value & the largest or smallest of 2 or 3 linear forms, possibly nested, clipped & 401 & 32 \\
smooth formulas & F & argmax & the class whose smooth function (sines plus a linear part) is largest; program: fitted quadratic forms & 682 & 5 \\
control policies & F & argmax & synthetic control policies: bang-bang with a dead zone, switching curves, steering by the larger component & 842 & 83 \\
tables & F & argmax & the label of the nearest of a few labelled points & 843 & 82 \\
smooth values & F & value & a smooth function clipped to $[-1,1]$; program: a fitted clipped quadratic & 130 & 1 \\
feedback values & F & value & saturated linear feedback, some with a dead zone & 200 & 20 \\
\midrule
All &  &  &  & 11,250 & 1,000 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The programs}

\paragraph{Format.}
Every program follows the program format of an earlier benchmark of the author \citep{tomar2026proving}.
A program is one Python function \texttt{def program(x):} of at most 50 lines of at most 100 characters (comments and blank lines
are not counted).
It holds at most 80 numeric constants; indices into \texttt{x}, 0 and 1 are not counted.
It has no text strings and no imports.
It may use arithmetic, comparisons, \texttt{if} statements, loops over fixed ranges, \texttt{abs}, \texttt{min}, \texttt{max} and
lists of constants.
It returns a class (argmax) or a number (value; a value program clips its own result to $[-1,1]$).
Programs run in a sandbox that holds the numerical library numpy and nothing else.
Apart from the regions of the planted part, the constants of the programs have at most two decimals.
The median program has \progConstMedian{} constants and \progLinesMedian{} lines; no program has more than \progConstMax{}
constants or more than \progLinesMax{} lines.

\paragraph{The loop form.}
The prover of Section~\ref{sec:proofs} cannot translate Python's \texttt{list.index}.
Two kinds of program end with it: programs that pick the largest of several forms (linear pieces and smooth formulas) end with
\texttt{return s.index(max(s))}, the position of the largest form, and table programs end with
\texttt{return rows[dist.index(min(dist))][d]}, the label of the nearest row.
In both, \texttt{list.index} returns the first position on ties.
In these programs the last line is replaced by a loop over the positions with a strict comparison, which also keeps the first
position on ties.
The two forms gave the same answer at the $3^d$ points of the grid $\{-1, 0, 1\}^d$ and at 100,000 uniform points.
The loop form is the entry's program; the card keeps the original.
\nLoopMain{} entries with $d = 2$ and 3 (\pctLoopMain\%) have a program in the loop form.

\paragraph{The sampled check.}
Before a network and its program enter the set, the program must pass the sampled check of the same benchmark
\citep{tomar2026proving}, unchanged.
For an argmax entry, the check compares network and program at 400,000 points, the grid points and uniform points, with more points
when the share of disagreeing points is close to 1\%.
It rejects the program if a one-sided 99.9\% Clopper--Pearson lower confidence bound on that share exceeds 1\%.
For a value entry, the check searches for the largest error, starting from the worst points it finds, and rejects the program if any
error exceeds 0.1.
The median argmax program disagrees with its network at \sampledMedian\% of the sampled points; \pctSampledLeTenth\% disagree at
0.1\% or less.

\subsection{What an entry holds}

An entry has four parts; a manifest lists the sha256 checksum of every file.
\begin{itemize}
\item \emph{The network}: a safetensors file with the float32 weights and biases of each layer, named \texttt{layers.$i$.weight}
  (outputs $\times$ inputs) and \texttt{layers.$i$.bias}; the layer sizes, the output kind, the input cube and the clip range are stored
  as metadata.
\item \emph{The program}: a Python file.
\item \emph{The proof}: one Lean file with the two theorems of Section~\ref{sec:proofs}; an argmax entry also lists the boxes in which
  network and program may still differ.
\item \emph{The card}: a JSON file with the entry's identifier, split and seed, the generator and the checksums of its code, and
  the rule family, shape, layer sizes, $d$, output kind, number of classes and clip range.
  It holds the training record (number of training points, epochs or steps, batch size, learning rate for the rule generator, and
  the training accuracy or the agreement with the rule) and the numbers of the sampled check (verdict, disagreement or largest error,
  number of points for argmax entries, and the program's lines, constants and digits).
  It also records the program's form (as generated, or the loop form with the original), the result of the near-duplicate screen,
  the sha256 checksums of network, program and proof, the proven bound, and the proof record: the theorem in words, its axioms,
  whether it was replayed, every attempt with its target and its CPU time where recorded, the budgets, and the number and total
  share of the listed boxes.
\end{itemize}

\subsection{Splits}

\paragraph{Seeds.}
Every random choice behind an entry follows from its seed: the rule, the training points and the initial weights (for the rule
generator, from the seed and its batch).
The seeds come from fixed ranges, one for each part of the set, that do not overlap each other or any range the author used before.
The ranges of the training, development and test splits and of the hard part are each cut in two halves, the first for the fitting
generator and the second for the rule generator; the planted part draws a block of seeds for each of its cells.
The generators and this seed scheme are public, so anyone can draw fresh networks for any split.

\paragraph{Sizes and mix.}
The plan fixed the attempted sizes: \nTrainLarge{} training, \nDev{} development and \nTest{} test entries, so that about 8,000,
1,000 and 1,000 would be proven.
All three splits follow one mix.
Each shape takes 15.5\% of a split, except 24-24-24, which takes 7\%: it is the shape that is hardest to prove, and it stays in the
set at half weight so that its share proven can be shown.
Inside every shape, 60\% of the entries have $d = 2$ and 40\% have $d = 3$.
Value networks make up 10 to 13\% of a split.
No rule family takes more than 22\% of the attempted entries, so that the plan's cap of 25\% of the proven entries holds even for the
kinds that are proven most often.
Within these limits a fixed selection procedure fills first the group of shape and $d$ that is furthest below its target, takes the rule families of a group in turn, and takes candidates in the order of the sha256 checksums of their identifiers.
The split of $d$ (60/40 rather than 55/45) was chosen by a criterion fixed beforehand, from a calibration test that reran the pilot's
timeouts with the larger budgets of Appendix~\ref{app:proofs}.
Over all entries with $d = 2$ and 3, the pilot's included, the largest share of one shape is \pctShapeMax\% and that of one rule family
\pctRuleKindMax\%.

\paragraph{The pilot.}
The first \nPilot{} training entries were made, proven and packaged end to end before the rest, as a pilot.
They stay in the training split as its pilot part and are counted apart.
Their mix differs a little from the others: the seven shapes have about equal numbers, and \pctDTwoPilot\% of the pilot's entries
have $d = 2$.
They were proven with 2 CPU-hours per entry and the prover's default of 1.5 million boxes (Appendix~\ref{app:proofs}).
The next \nStageOne{} training entries were proven as a first stage of the large run, which would have stopped below 90\% proven;
then came the remaining \nTrainRest{} training entries and the other splits.

\paragraph{Near-duplicates.}
Two networks are near-duplicates if they have the same $d$ and output kind (and, for argmax networks, the same number of classes) and
agree at 97\% or more of 20,000 fixed uniform points (argmax), or differ by less than 0.1 at 99\% or more of them (value).
Every candidate was screened against \nRefAll{} reference networks, none of which may enter the set: the \nRefBench{} networks with
at most four inputs of the earlier benchmark \citep{tomar2026proving}, and \nRefTOne{} + \nRefTThree{} test networks and \nRefHeld{}
held-out networks of the author's earlier experiments with the same generators.
The splits were then screened against each other.
When an entry nearly copied an entry of another split, the entry of the later split (in the order training, development, test, hard
part) was dropped and the selection was made again, until no such pair was left; this took \nSelectRounds{} rounds and dropped
\nNearDropDev{} development and \nNearDropTest{} test candidates.
The pilot's entries took part in this screen.
A final leak check over all folders ran \nLeakChecks{} checks (a static scan of the generators' code, the names and seeds of the
earlier benchmark's networks, exact copies of its networks, near-duplicates of the reference networks, and near-duplicates between the
splits) and found \nLeakViolations{} \leakViolationsWord.

\paragraph{The withheld test split.}
The test split is released without its programs and proofs.
Its public part holds the networks and short cards: an identifier (numbered in the sha256 order of the network files), the shape,
layer sizes, $d$, output kind, number of classes and clip range, the sha256 checksums of network and program and, once proven, the
bound and the checksum of the proof, and the size of the program (its number of constants).
Seeds, rule families, the other numbers of the sampled check and the programs are kept back.
The test split's seeds start at two secret offsets inside its range, one for each generator, drawn once from the operating system's
random source and kept with the private files.
So the test networks cannot be made again from the public seed scheme alone (Section~\ref{sec:limits} says what a search of
the seed range could do), although anyone can draw a fresh test set with it.
One departure from the plan: after the screen between the splits, one group of the test split (no hidden layer, $d = 2$) came out
short of its target.
The group was filled with the next batches of that group under the public seed scheme, from the test split's secret offset.
The other splits do not depend on the test split, so they did not change.

\subsection{The planted part}

The planted part serves a task in which a reader must find a small region that a small random sample can miss (a uniform draw of 1,024 points misses \pctPlantedMissedSmallK\% of the test
regions)
(Section~\ref{sec:tasks}).
Its design was fixed before any planted network was made.

\paragraph{Planted networks and twins.}
A planted network is trained on a rule, drawn by the rule generator from its argmax kinds (for this part these include control policies
and tables), and one small region where the answer is a different class.
The region is an axis-aligned box, a rotated box (a box in rotated coordinates) or a ball, and it covers 0.1\% to 1\% of the input cube.
Inside the region the answer is the class that the rule gives least often there, on at most 5\% of the region.
Every planted network has a twin: the same rule without the region, trained on the same points.
The program of a planted network states the region first and then the rule; the twin's program is the rule alone.
Planted networks are trained like the rule generator's networks, except that a quarter of the training points are drawn near the
region (within 1.5 times its size), because a uniform sample holds only a few points inside it.

\paragraph{Cells.}
The design has \nPlantedCells{} cells: the shapes 8, 16, 32-32, 24-24-24 and 100-100 (the smaller shapes leave no room for a region
beside a rule), $d = 2$ and 3, four bins of region volume of equal width on a log scale (0.100--0.178\%, 0.178--0.316\%,
0.316--0.562\% and 0.562--1.000\% of the cube), the three region types, and 2 or 4 classes.
Each cell has a quota of 4 or 5 pairs, \nPlantedQuota{} pairs in total.

\paragraph{Keep criteria.}
A planted network is kept only if
(1) it agrees with its rule, region included, at 99\% or more of 100,000 uniform points,
(2) it gives the region's class at 90\% or more of 5,000 points drawn uniformly inside the region, and
(3) at least 50 of the sampled check's own 400,000 points fall inside the region and get the region's class from the network, so
that the check can see the region.
Its twin is kept only if it agrees with the rule at 99\% or more of 100,000 uniform points.
Both programs must then pass the sampled check, and both networks the near-copy screen.

\paragraph{Splits.}
The pairs are taken in the order of cells and seeds: every tenth pair goes to the test split, the fifth of every ten to the
development split, and the rest to the training split; a twin goes where its planted network goes.
A pair with a near-duplicate in another split is passed over for the next pair of its cell (\nPlantedPassedOver{} pairs).
The public planted test part holds networks and short cards only; whether a network is planted or a twin, its partner, its region and
its program are kept back.

\paragraph{The shortfall and its cause.}
Of the \nPlantedQuota{} planned pairs, \nPlantedPairs{} were made: \nPlantedPairsTrain{} for training, \nPlantedPairsDev{} for
development and \nPlantedPairsTest{} for test.
The shortfall of \nPlantedShort{} pairs lies in \nPlantedShortCells{} cells, all of them with one hidden layer:
\nPlantedShortEightDThree{} of the \nPlantedCellsPerShapeD{} cells of shape 8 at $d = 3$, \nPlantedShortSixteenDThree{} of shape 16
at $d = 3$, \nPlantedShortEightDTwo{} of shape 8 at $d = 2$ and \nPlantedShortSixteenDTwo{} of shape 16 at $d = 2$.
Every short cell had used up its kept pairs, and \nPlantedEmptyCells{} cells kept no pair at all in 4,096 seeds.
The cause: with one hidden layer of 8 or 16 units at $d = 3$, a network almost never carries the rule and the region together
at the thresholds of the design.
The three wider shapes filled their quotas (\nPlantedPairsThirtyTwo{} pairs each).
Two departures from the plan, both fixed before any planted entry was selected: cells that were short after 1,024 seeds could draw up
to 4,096 seeds, the stopping rule of the earlier planted design; and the sampled check and the screen ran on the first kept pairs of
each cell (the quota plus 8), with further pairs checked in seed order for a cell that came out short, until it had its quota plus two
passing pairs or no kept pair was left.

\subsection{The hard part}

The hard part holds \nHard{} networks with $d = 4$, in the same shapes, mix and rule families, from their own seed range.
They were attempted with a smaller CPU cap (Appendix~\ref{app:proofs}) and are published with the share proven.
They are not counted among the entries with $d = 2$ and 3, and their failures feed the proving task (Section~\ref{sec:tasks}).

\section{The proofs in detail}\label{app:proofs}

\subsection{The theorems in Lean}

\paragraph{Real arithmetic and float32 arithmetic.}
Each proof file states its theorem in two forms, for two meanings of the network's output.
The theorem \texttt{main\_exact} uses \texttt{netR}, the network computed in real arithmetic from the stored weights; it is
Equation~\eqref{eq:argmax} or~\eqref{eq:value} as written.
The theorem \texttt{main} is stronger.
It quantifies over every input $x'$ with \texttt{Near}~$x'$~$x$, which says that each coordinate of $x'$ is within $2^{-23}$ of that of
$x$ (a rounded input), and over every output $y$ with \texttt{MNet net}~$x'$~$y$, which says that $y$ is a possible result of evaluating
the network at $x'$ in float32 arithmetic; the program is read at the same $x'$.
In \texttt{MNet}, every product and every sum may be off by a relative error of $2^{-23}$ plus an absolute error of $2^{-100}$ (the
relation \texttt{Rnd}).
A product may also carry no rounding error, as in a fused multiply-add, and the terms of a sum may be added in any order and
with any bracketing (the relation \texttt{MSum}).
Overflow is not modelled.
For an argmax entry, \texttt{main} states
\begin{equation}\label{eq:main}
  \operatorname{vol}\bigl\{\, x \in [-1,1]^d : \exists\, x', y \;\; \mathtt{Near}\ x'\ x \,\wedge\, \mathtt{MNet}\ N\ x'\ y
  \,\wedge\, \neg\, \mathtt{Picks}\ y\ P(x') \,\bigr\} \;\le\; \beta \cdot \operatorname{vol}\bigl([-1,1]^d\bigr),
\end{equation}
where \texttt{Picks}~$y$~$k$ says that output $k$ of $y$ is strictly larger than every other output.
So an input counts against the bound if some rounded input and some modelled evaluation there fail to pick the program's class.
For a value entry, \texttt{main} states that $|P(x') - \max(-1, \min(1, y))| \le 0.1$ for every $x$ in the cube, every $x'$ with
\texttt{Near}~$x'$~$x$ and every output $y$ with \texttt{MNet net}~$x'$~$y$.
Evaluation in real arithmetic is one of the modelled evaluations (the lemma \texttt{MNet.exact}), so \texttt{main\_exact} follows
from \texttt{main}.

\paragraph{The listed boxes.}
The search cuts the input cube $[-1,1]^d$ in half along one input, cuts the halves again, and so on; the leaves of this tree are
dyadic boxes.
For each leaf the kernel obtains, in integer arithmetic, an upper bound on the share of the leaf where the network may fail to
pick the program's class, in units of $2^{-20}$ of the leaf, and it checks that these shares add up to at most a budget that is
itself at most the stated bound.
No theorem says which leaves came out at zero: where the undecided volume lies is the search's result, not a verified statement.
An argmax entry lists the boxes the proof search left undecided, each with the share the search left undecided (possibly all of
it); the released cards describe the list in these terms.
The listed volume is a floating-point estimate by the search, and the checked budget exceeds it by a median of
\pctBudgetGapMedian\% of the cube over the \nBudgetGapEntries{} argmax proofs of the public parts (90\% quantile
\pctBudgetGapNinety\%, largest \pctBudgetGapMax\%); every budget is within its bound.
A sampled check asked whether the kernel gives a share of zero to every leaf the search decided.
For each shape it drew one argmax proof at $d = 2$ and two at $d = 3$ with a fixed seed, among the proofs of at most median kernel
time in their cell and with at least one decided leaf, to keep the runs short, with the worked example of Figure~\ref{fig:example} in place of one draw: \nLeafProofs{} proofs.
Every decided leaf of these proofs went into Lean theorems, checked by kernel evaluation, stating that its share is zero
(\nLeafTheorems{} theorems, \nLeafDecided{} leaves), and every theorem held.
As a control, \nLeafControl{} listed leaves of the worked example asserted to have a share of zero all failed.
For a value entry every leaf is decided.
A proven argmax entry lists a median of \undecMedian{} boxes, whose undecided parts make up a median of \givenUpMedian\% of the
cube.

\subsection{The hypotheses and what meets them}

\paragraph{What meets the hypotheses.}
A theorem says something about a network in use only if that use meets its hypotheses.
Table~\ref{tab:hyp} lists each hypothesis of the two theorems and what meets it: a theorem, or a recorded run.
The theorems also speak of the network \texttt{net} and the program \texttt{program} written in the proof; that these are the entry's
files is not a Lean statement, and the table lists it as well.

\paragraph{A recorded float32 run.}
A script compared float32 evaluation with the rounding model on \nRuleTwelveNets{} proven networks, \ruleTwelveSamplePhrase, at the $3^d$ grid points and 10,000 uniform points of the cube for each network, rounded to float32 (\nRuleTwelvePoints{} inputs in total).
It evaluated each network in five orders (a plain loop, a loop of fused multiply-adds, a fused chain with the bias added last, and
pairwise sums with and without a fused first level) and with the matrix product of the numpy library.
Each of the \ruleTwelveOpsBillion{} billion products, additions and fused steps was compared with its value in real arithmetic on
its float32 operands (the largest cases and a random sample recomputed in rational arithmetic), and every one lies within the bound
of \texttt{Rnd}; the largest error is \ruleTwelveRatio{} of the bound, as rounding to nearest gives.
The library does not show the order of its sums, so each of its \nRuleTwelveUnits{} unit values was matched bit for bit against
orders checked in the same way; all but \nRuleTwelveIntervalUnits{} match one, and those lie inside the set of values that the
model allows.
Rounding moved the inputs by at most \ruleTwelveNearRatio{} of $2^{-23}$, within \texttt{Near}.
The same script scanned all \nRuleTwelveScan{} networks of the set: the largest weight is \ruleTwelveMaxWeight{} in magnitude,
far below the $2^{26}$ the model needs, and no product, partial sum or value of any modelled evaluation can exceed
\ruleTwelveMaxValue{}, so none overflows.
The run covers one processor and one build of the linear-algebra library; arithmetic in a lower precision, such as float16 or
TF32, is not within the model.

\begin{table}[t]
\centering
\small
\caption{The hypotheses of the two theorems, and what meets each. The argmax form of \texttt{main} has them inside the set it
bounds (Equation~\eqref{eq:main}); the value form has them as arguments.}
\label{tab:hyp}
\begin{tabular}{@{}p{3.5cm}p{2.0cm}p{3.7cm}p{5.8cm}@{}}
\toprule
\raggedright Hypothesis & \raggedright In & \raggedright Met by a theorem & \raggedright Met by a recorded run or a standard\tabularnewline
\midrule
\raggedright $x \in [-1,1]^d$ (\texttt{unitBox}) & \raggedright \texttt{main}, \texttt{main\_exact} &
\raggedright none needed: it is the domain of the claim &
\raggedright the input cube stated on every card as the network's domain; inputs outside it are not covered\tabularnewline
\raggedright \texttt{Near}~$x'$~$x$: every coordinate of $x'$ within $2^{-23}$ of $x$ & \raggedright \texttt{main} &
\raggedright \texttt{near\_refl}: $x' = x$ meets it &
\raggedright rounding an input of $[-1,1]$ to float32 moves it by at most $2^{-23}$, in any IEEE~754 rounding mode; at most
\ruleTwelveNearRatio{} of $2^{-23}$ in the recorded float32 run\tabularnewline
\raggedright \texttt{MNet net}~$x'$~$y$: $y$ is a possible float32 evaluation & \raggedright \texttt{main} &
\raggedright \texttt{MNet.exact}: evaluation in real arithmetic (\texttt{netR}) meets it, which gives \texttt{main\_exact} &
\raggedright float32 evaluation on a machine, if it stays within the model: each product and sum within $2^{-23}$ relative plus
$2^{-100}$ absolute (IEEE~754, any rounding mode, with or without flushing tiny numbers to zero), in any order, with or without fused
multiply-add, and no overflow. The recorded float32 run finds every operation of five orders and of a library product on
\nRuleTwelveNets{} networks within this bound, and no network of the set can overflow\tabularnewline
\raggedright \texttt{net} and \texttt{program} are the entry's network and program & \raggedright (reading) &
\raggedright none: not a Lean statement &
\raggedright the check command's binding step recomputes both from the entry's files and compares them with the proof; in a recorded
run all \nBindPassed{} proven entries of the set pass, the test parts included\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\subsection{How the network enters Lean}

Every float32 number is a dyadic rational, an integer divided by a power of two.
The proof writes each layer of the network as integers over one power of two: the weight in row $j$ and column $k$ of layer $i$ is
$W^{(i)}_{jk} / 2^{s_i}$ and the bias of row $j$ is $b^{(i)}_j / 2^{s_i}$, with integers $W^{(i)}_{jk}$ and $b^{(i)}_j$, where $s_i$ is
the smallest exponent that makes every weight and bias of the layer an integer when multiplied by $2^{s_i}$.
So the proof holds the stored weights without rounding.
The checking engine of the proof works on a packed form of the same numbers; a theorem checked by the kernel states that the packed
form belongs to the network.
The program enters twice: as a syntax tree, which the engine evaluates, and as a readable function on real numbers, in which the
theorems are stated; a further theorem proves the two equal.
The checking command of Appendix~\ref{sec:proofs:check} also confirms that the network and the program in the proof are those of the
entry's files.

\subsection{How the proofs were made}

\paragraph{The prover.}
The proofs were made by the published prover of the earlier benchmark \citep{tomar2026proving}, with its logic, its Lean library and
its checks unchanged; only its budgets were set, as described below.
For one entry, the prover first checks the program against the program format and translates it into a syntax tree, which must
agree with the Python program at 20,000 points to within $10^{-9}$.
It then searches, in floating-point arithmetic, for a tree of boxes that settles the claim, bounding the network on each box by
affine enclosures (a centre, slopes in each input, and a radius), with two searches in different orders of the boxes for argmax
entries.
It writes the network, the program and the tree as Lean files, in which every box is checked by the kernel evaluating integer
arithmetic, and finally compiles the files, reads the axioms on which the two final theorems depend, and replays every compiled
module.
The floating-point search is not trusted: the kernel checks every box again in integer arithmetic.
In \nOtherMain{} entries with $d = 2$ and 3, in every split, and in \nOtherHard{} of the hard part, Lean rejected a file of the proof
because a box that the search had accepted did not hold in integer arithmetic; these entries count as failures of the kind ``other''.

\paragraph{Two stages of the bound.}
For an argmax entry, the prover first proves the entry condition, $\beta = 1\%$.
With the CPU time left in the entry's budget, it then tries tighter bounds on the ladder 0.1, 0.2, 0.3 and 0.5\%.
It starts at the smallest rung that is at least 1.5 times the entry's sampled disagreement, and steps up to the next rung after a
failure.
The first tighter bound proven replaces the 1\% proof; if none is proven, the 1\% proof stands.
If the 1\% proof fails, the entry is not proven.
A value entry is proven at the tolerance 0.1 alone.
This ladder departs from the plan, which had the prover try 0.1\% and fall back to 1\%.
It was adopted during the pilot, because a search stops as soon as it reaches its target, so that a 1\% proof hides how close
most programs are to their networks.

\paragraph{Budgets.}
Each entry has a cap on the CPU time of all its attempts together and a limit on the number of boxes in one search.
Argmax networks with hidden layers and $d = 2$ or 3 have 4 CPU-hours and 3 million boxes.
Argmax networks with hidden layers in the hard part have 2 CPU-hours and 3 million boxes.
All other entries, value networks and networks without a hidden layer, have 2 CPU-hours (the set's cap) and the prover's published
1.5 million boxes.
The search keeps its own published limits, 900 seconds for each of its searches and a depth of 60 cuts; Lean has 3,000 seconds for
each file of boxes.
An entry stopped by the CPU cap or by a limit of the search before its 1\% proof counts as a timeout.

\paragraph{The pilot.}
The pilot's \nPilot{} entries were proven before these budgets and this order were fixed, with 2 CPU-hours per entry and 1.5
million boxes, in two runs and a rerun with a fresh cap.
The first run tried 0.1\% where the sampled check's lower confidence bound allowed it, and 1\% for the other entries and after a
failure.
A second run climbed the ladder with the CPU time left under the same cap, and entries whose cap had been spent in part under
the first rule were run once more with a fresh cap, whose new proofs were added.
The pilot showed that trying the tightest target first under one cap leaves entries unproven that 1\% alone would prove; this is why
the large run proves 1\% first.

\paragraph{Axioms and replay.}
For every proof, Lean's \texttt{\#print axioms} lists, for both final theorems, only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}: the three axioms on which Lean's standard library and Mathlib rest.
A proof that depends on no other axiom contains no unproven step; in particular it uses no \texttt{sorry}, Lean's placeholder for a
missing proof.
The boxes are checked by kernel evaluation (\texttt{decide +kernel}), never by compiled code (\texttt{native\_decide} is not used).
After compilation, \texttt{leanchecker} loads every compiled module of the proof by its name and checks every declaration again in a
fresh kernel.
The versions are Lean~4.35.0 and Mathlib at its tag v4.35.0.

\subsection{Results in detail}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Proofs of the entries with $d=2$ and 3, all splits, by shape and input dimension. Share: proven among the finished attempts. Timeouts: stopped at the CPU cap, the box limit or the box search's own time or depth limit. Other: Lean rejected a file of the proof. Bound: the median proven bound of the argmax entries, in percent of the input cube. CPU: the median CPU seconds of a finished entry, all attempts included.}
\label{tab:proofs}
\begin{tabular}{lrrrrrrrr}
\toprule
Shape & $d$ & Attempted & Proven & Share (\%) & Timeouts & Other & Bound (\%) & CPU (s) \\
\midrule
none & 2 & 1,035 & 1,033 & 99.8 & 2 & 0 & 0.5 & 56 \\
4 & 2 & 1,019 & 1,001 & 98.2 & 18 & 0 & 0.3 & 63 \\
8 & 2 & 1,047 & 1,021 & 97.5 & 26 & 0 & 0.3 & 74 \\
16 & 2 & 1,044 & 1,031 & 98.8 & 13 & 0 & 0.5 & 68 \\
32-32 & 2 & 1,049 & 1,046 & 99.7 & 3 & 0 & 0.5 & 130 \\
24-24-24 & 2 & 479 & 477 & 99.6 & 0 & 2 & 0.5 & 158 \\
100-100 & 2 & 1,032 & 1,027 & 99.5 & 4 & 1 & 0.5 & 235 \\
all & 2 & 6,705 & 6,636 & 99.0 & 66 & 3 & 0.5 & 77 \\
\midrule
none & 3 & 701 & 686 & 97.9 & 15 & 0 & 0.3 & 125 \\
4 & 3 & 719 & 697 & 96.9 & 22 & 0 & 0.2 & 508 \\
8 & 3 & 689 & 651 & 94.5 & 38 & 0 & 0.3 & 594 \\
16 & 3 & 695 & 664 & 95.5 & 31 & 0 & 0.5 & 525 \\
32-32 & 3 & 689 & 577 & 83.7 & 112 & 0 & 1 & 2,604 \\
24-24-24 & 3 & 345 & 286 & 82.9 & 52 & 7 & 1 & 3,603 \\
100-100 & 3 & 707 & 601 & 85.0 & 106 & 0 & 0.5 & 5,060 \\
all & 3 & 4,545 & 4,162 & 91.6 & 376 & 7 & 0.5 & 735 \\
\midrule
all & 2, 3 & 11,250 & 10,798 & 96.0 & 442 & 10 & 0.5 & 151 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Share proven.}
Of the \nAttMain{} attempted entries with $d = 2$ and 3, all splits included, \nProvenMain{} are proven, \pctProvenMain\%\finNoteMain%
\openNoteMain.
The plan asked for at least 10,000 proven entries with $d = 2$ and 3 and at least 90\% of the attempts proven.
By split: \nProvenTrain{} training entries (the pilot's included), \nProvenDev{} development entries and \nProvenTest{} test entries
are proven.
At $d = 2$ the share is \pctProvenDTwo\%, at $d = 3$ \pctProvenDThree\%; argmax entries \pctProvenArgmax\%, value entries
\pctProvenValue\%.
Table~\ref{tab:proofs} and Figure~\ref{fig:shapes} give them by shape and $d$.
At $d = 2$ every cell has \pctCellMinDTwo\% or more; at $d = 3$ the shares run from \pctCellMinDThree\% to \pctCellMaxDThree\%,
lower in the larger shapes, with the lowest in the cell \cellLowest.
By rule family the share runs from \pctRuleLowest\% (\ruleLowest) to \pctRuleHighest\% (\ruleHighest).
Among the proven entries, the largest share of one shape is \pctProvenShapeMax\% and that of one rule family \pctProvenRuleMax\%;
the plan caps both at 25\%.

\paragraph{Failures.}
Of the entries with $d = 2$ and 3, \nTimeoutMain{} timed out: \nTimeoutCpuMain{} at the CPU cap, \nTimeoutBoxesMain{} at the box
limit, \nTimeoutTimeMain{} at the search's time limit and \nTimeoutDepthMain{} at its depth limit.
For \nOtherMain{} more, Lean rejected a file of the proof.
Of the failures, \pctFailDThree\% are at $d = 3$, most of them in the larger shapes (Table~\ref{tab:proofs}).
The prover either proves the claim or gives up; it never refutes a program.
So a failure says only that the budget did not suffice or that Lean did not confirm a box the floating-point search had
accepted.

\paragraph{The hard part.}
Of the \nAttHard{} entries with $d = 4$, \nProvenHard{} are proven, \pctProvenHard\%\finNoteHard\openNoteHard{}
(Table~\ref{tab:hard}).
Of its \nTimeoutHard{} timeouts, \nTimeoutCpuHard{} were at the CPU cap of 2 CPU-hours.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{The hard part: networks with $d=4$ inputs, by shape. Columns as in Table~\ref{tab:proofs}. Budgets: 2 CPU-hours per entry; 3 million boxes for argmax networks with hidden layers, 1.5 million otherwise.}
\label{tab:hard}
\begin{tabular}{lrrrrrrr}
\toprule
Shape & Attempted & Proven & Share (\%) & Timeouts & Other & Bound (\%) & CPU (s) \\
\midrule
none & 155 & 144 & 92.9 & 11 & 0 & 0.2 & 70 \\
4 & 155 & 120 & 77.4 & 35 & 0 & 1 & 7,202 \\
8 & 155 & 84 & 54.2 & 71 & 0 & 1 & 7,210 \\
16 & 155 & 95 & 61.3 & 60 & 0 & 1 & 5,204 \\
32-32 & 155 & 37 & 23.9 & 118 & 0 & 1 & 7,227 \\
24-24-24 & 70 & 15 & 21.4 & 55 & 0 & 1 & 7,221 \\
100-100 & 155 & 20 & 12.9 & 133 & 2 & 1 & 7,235 \\
\midrule
all & 1,000 & 515 & 51.5 & 483 & 2 & 1 & 7,209 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The planted part.}
Of the \nAttPlanted{} planted networks and twins, \nProvenPlanted{} are proven, \pctProvenPlanted\%\finNotePlanted\openNotePlanted.
A pair of the planted part counts in its task only if both of its networks are proven: \nPlantedBothProven{} pairs of
\nPlantedPairs{}, \nPlantedBothProvenTest{} of the \nPlantedPairsTest{} test pairs.

\paragraph{Bounds.}
Table~\ref{tab:bounds} shows the proven bounds of the \nArgmaxProvenMain{} proven argmax entries with $d = 2$ and 3.
The median bound is \boundMedian\% of the cube; \pctBoundLeThreeTenths\% are at 0.3\% or below, and \nBoundTenth{} entries
(\pctBoundTenth\%) at 0.1\%, the part that the plan calls tight.
The plan aimed at a median of 0.3\% or less; the median is reported as it came out.
What holds the median is the rule, not the prover.
The rule lets the prover try no rung below 1.5 times the entry's sampled disagreement, and the median of that lowest allowed rung is
\lowTargetMedian\%.
Of the proven argmax entries, \pctAtLowTarget\% are proven at their lowest allowed rung or tighter; \nBelowLowTarget{} of them, all
from the pilot's first run, are tighter than it.
A smaller median would need programs that disagree less with their networks, or a smaller margin than 1.5, rather than a stronger
prover.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Proven bounds of the argmax entries with $d=2$ and 3, all splits. The lowest target allowed (the 1.5$\times$ floor) is the smallest rung of the ladder at least 1.5 times the entry's sampled disagreement; the prover may not try below it.}
\label{tab:bounds}
\begin{tabular}{rrrr}
\toprule
Bound (\% of the cube) & Lowest target allowed & Proven bound & Share of proven (\%) \\
\midrule
0.1 & 1,137 & 1,155 & 12.3 \\
0.2 & 1,621 & 1,582 & 16.9 \\
0.3 & 1,310 & 1,280 & 13.7 \\
0.5 & 1,981 & 1,944 & 20.8 \\
1 & 3,305 & 3,393 & 36.3 \\
\midrule
all & 9,354 & 9,354 & 100.0 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Cost.}
Proving every part of the set, the test parts included, took \cpuHoursAll{} CPU-hours, about \$\dollarsAll{} at the spot price of
\$\pricePerVcpuHour{} per vCPU-hour of the prover machines.
A finished entry with $d = 2$ or 3 took a median of \cpuMedianMain{} CPU-seconds (\centsMedianMain{} cents) and a mean of
\cpuMeanMain{} CPU-seconds, all attempts included.
Entries with $d = 3$ took \pctCpuDThree\% of this CPU time, and entries that were not proven \pctCpuInTimeouts\%.
Compiling the box files of a proof with Lean took a median of \kernelMedian{} seconds, summed over the files.
The machines cost more than the CPU time alone, because the memory of the Lean processes, not the
number of processors, limited how many proofs a machine could run at once.

\subsection{Checking on a clean machine}\label{sec:proofs:check}

One command checks one entry.
It (1) confirms that the proof is about this network and this program, comparing the integers in the proof with the network file,
the program in the proof with the program file, and the bound in the theorem with the card, (2) compiles the proof with Lean and the
released library, (3) reads the axioms of the two theorems, and (4) replays the compiled module with \texttt{leanchecker}.
For the \nProvenMain{} proofs with $d = 2$ and 3, the prover's own Lean time per proof has a median of \kernelMedian{} seconds; \pctKernelOverHour\% of the proofs took more than an hour, the longest \kernelMaxHours{} hours.
Step (1) was run on all \nBindProven{} proven entries of the set, the test parts included, and every one passed.
The step can fail: on copies of \nBindFaultCopies{} development entries, four with one planted fault each and one unchanged, it
caught a changed integer of the network in the proof, another entry's program and a changed bound on the card, left a missing
proof unchecked, and passed the unchanged copy.
The command was tested on a standard machine (\cleanVcpus{} vCPUs, \cleanMemGB{} GB, no network).
An offline bundle with the Lean toolchain and the compiled Mathlib, \bundleGB{} GB packed and \cleanUnpackGB{} GB unpacked, took
\cleanUnpackSec{} seconds to unpack, and the published library \cleanLibrarySec{} seconds to build: about \cleanSetupMin{} minutes in
all.
Then \cleanEntries{} pilot entries, one of every shape and output kind, each with a proof of median size for its group, were
checked one after another, and all passed.
A check took a median of \cleanMedian{} seconds; \cleanUnderThirty{} of the \cleanEntries{} took less than 30 seconds, and the
longest took \cleanMax{} seconds, because a single Lean process compiles the whole one-file proof where the prover compiled its
modules in parallel.
A proof file has a median size of \proofMBMedian{} MB (largest \proofMBMax{} MB); the published proofs of the training and
development splits take \proofGBTotal{} GB.
A second command scores the programs of a reader on a split with the sampled check; on the same kind of machine it judged the
\scoreEntries{} reference programs of the pilot in \scoreSeconds{} seconds.

\section{Tasks and baselines in detail}\label{app:tasks}

The plan's fourth task, telling whether two networks compute the same function, was dropped before any test result: the set holds
no two trainings of one rule, and making them would need a new generation run.
Proving, the fourth task below, takes its place.

\subsection{Weights to program}

\paragraph{The task and its score.}
A single share of programs that pass would reward length: a search can fit long polynomial programs to most networks, while the
point of a program is to be short.
The score is therefore a curve: the share of the proven test entries for which the method's program is proven, with the theorem,
prover, budgets and checks of Section~\ref{sec:proofs}, and has at most 5, 10, 20, 40 or 80 constants, counted as the program format
counts them.
We also report the shares of programs that pass the sampled check at the same sizes, and the shares within the size of the
entry's reference program and within twice that size.

\paragraph{Methods.}
(a)~\emph{Fitting search.}
A search fits programs of a few fixed families to the network's answers at sample points: for argmax networks the class whose
polynomial form is largest, of degree 1 to 6 as far as the forms fit within 80 constants, or a decision tree of depth at most 4;
for value networks a clipped polynomial of degree 1 to 6, or the largest or smallest of 2 or 3 linear forms.
Constants are rounded to three significant digits and refined; the candidates are ranked on 400,000 points, and the best ones are
judged by the sampled check.
The search has 60 CPU-seconds of one core per network, and its program is the best candidate that the check does not refute.
(b)~\emph{Search with a length limit.}
From the same run, for each limit of 5, 10, 20, 40 and 80 constants, the best candidate within the limit that the check does not
refute; one program per network and limit.
(c)~\emph{The trained reader.}
A language model with 9 billion parameters (Qwen3.5-9B with LoRA adapters) receives the network through a learned encoder, one
vector per unit computed by a graph network from the weights, instead of as text, and writes a program.
The reader and its encoder were fine-tuned on 300,000 networks of the rule generator with their programs, drawn from seed ranges
disjoint from the set's; those networks were not screened against the set's test split.
It writes one reply per network, with temperature 0.6, top-p 0.95 and at most 2,048 new tokens.
(d)~\emph{The reader with tuned constants.}
The program of (c) keeps its text and structure; only its numeric constants are tuned against the network, for 60 CPU-seconds of
one core per program.
Where the tuner writes no program, the program of (c) stands.
(e)~\emph{Frontier models.}
Four large language models each read the weights once, as text, with no tools and no feedback, with the prompt of the earlier
benchmark (its condition~A) \citep{tomar2026proving}: Claude Opus 5.6, Gemini 4 Argon, DeepSeek V4.1 Flash 1017 and Claude Sonnet 5.6.
DeepSeek V4.1 Flash 1017 has open weights, so anyone can rerun it.
Two of the four come from one developer, because the newest model of a third developer was refused by the list of models allowed to the
account used, and a newer model of the first developer was refused by quota.
They read \nFrontierNets{} test networks drawn with seed 0 and stratified by shape and $d$, in a fixed order with 12 networks
open at a time, under a cost cap of \$400, and are compared on the \nFrontierDone{} networks that all four read.
An attempt could hold at most 64,000 output tokens, thinking included, and at most 32,000 for DeepSeek V4.1 Flash 1017, whose
API client caps it there.
\nFrontierCutOpus{} attempts of Claude Opus 5.6, \nFrontierCutArgon{} of Gemini 4 Argon, \nFrontierCutDeepSeek{} of DeepSeek V4.1
Flash 1017 and \nFrontierCutSonnet{} of Claude Sonnet 5.6 ended at their limit, and \frontierCutNote.
Claude Opus 5.6 refused \nFrontierRefusalsOpus{} attempt, which was not sent again and counts as a miss.
Two calls to Gemini 4 Argon hung for more than two hours without an answer or an error, because the API client sets no time limit
for that model; the run was stopped, and only those two attempts were made again, so every model has one attempt per network.
The calls cost \$\usdFrontierAll{} in total by the API client's log, \$\usdFrontierDry{} of it for a trial on development
networks (the plan's cap was \$400); the two calls that hung are not in the ledger.

For (a), (b) and (d), the 60 seconds are the CPU time of a process with one thread; judging by the sampled check is not counted, and
a step under way when the time runs out is finished.
The median search took \fitCpuMedian{} CPU-seconds; \nFitOverrun{} of the \nBaseEntries{} searches ran past 60.5 seconds, the
longest to \fitCpuMax{} seconds.
No tuning ran past \tuneCpuMax{} seconds.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{2pt}
\caption{Proven programs within the size of the reference program, by shape (ordered by the median number of parameters, weights and biases, of its proven test entries: the column parameters) and by $d$, in percent with 95\% Clopper--Pearson intervals: methods (a), (b) and (d) on the proven test entries, the frontier models on their networks (the second n). Not preregistered.}
\label{tab:sizecut}
\begin{tabular}{lrrrrrrrrrr}
\toprule
 & parameters & n & (a) & (b) & (d) & n & Opus & Argon & DeepSeek & Sonnet \\
\midrule
none & 12 & 166 & 77 (70--83) & 90 (84--94) & 62 (54--69) & 25 & 80 (59--93) & 84 (64--95) & 8 (1--26) & 52 (31--72) \\
4 & 27 & 165 & 9 (5--15) & 29 (22--37) & 38 (30--45) & 25 & 80 (59--93) & 88 (69--97) & 0 (0--14) & 28 (12--49) \\
8 & 50 & 159 & 4 (1--8) & 20 (14--27) & 40 (32--48) & 25 & 52 (31--72) & 76 (55--91) & 0 (0--14) & 8 (1--26) \\
16 & 99 & 163 & 3 (1--7) & 24 (18--31) & 47 (39--55) & 25 & 84 (64--95) & 76 (55--91) & 0 (0--14) & 12 (3--31) \\
32-32 & 1,283 & 157 & 3 (1--6) & 26 (19--34) & 35 (28--43) & 24 & 42 (22--63) & 0 (0--14) & 0 (0--14) & 8 (1--27) \\
24-24-24 & 1,371 & 71 & 3 (0--10) & 30 (19--42) & 20 (11--31) & 11 & 27 (6--61) & 0 (0--28) & 0 (0--28) & 0 (0--28) \\
100-100 & 10,703 & 157 & 5 (2--10) & 30 (23--38) & 34 (27--42) & 25 & 20 (7--41) & 0 (0--14) & 0 (0--14) & 8 (1--26) \\
\midrule
$d=2$ &  & 639 & 13 (11--16) & 36 (32--40) & 44 (40--48) & 98 & 59 (49--69) & 51 (41--61) & 2 (0--7) & 17 (10--26) \\
$d=3$ &  & 399 & 21 (17--25) & 37 (33--42) & 37 (33--42) & 62 & 55 (42--68) & 50 (37--63) & 0 (0--6) & 19 (10--31) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Weights to program on the 1,038 proven test entries: the share of entries whose program has at most the given number of constants and is proven (the score), or passes the sampled check. Ref.: the size of the entry's reference program. Method (b) has one program per limit; in its reference columns the proven row counts its shortest proven program and the sampled row its shortest program that passes the check.}
\label{tab:length}
\begin{tabular}{llrrrrrrr}
\toprule
Method &  & $\le 5$ & $\le 10$ & $\le 20$ & $\le 40$ & $\le 80$ & $\le$ ref. & $\le 2\times$ref. \\
\midrule
(a) fitting search & proven & 1.9 & 23.8 & 30.3 & 34.5 & 38.3 & 16.2 & 25.8 \\
 & sampled & 2.1 & 24.3 & 32.0 & 48.4 & 89.3 & 16.6 & 30.9 \\
\addlinespace
(b) search, length limit & proven & 11.2 & 51.3 & 68.9 & 59.2 & 38.3 & 36.3 & 65.3 \\
 & sampled & 11.7 & 54.1 & 77.0 & 86.3 & 89.3 & 38.8 & 72.6 \\
\addlinespace
(c) trained reader & proven & 4.4 & 5.9 & 5.9 & 5.9 & 5.9 & 4.8 & 5.9 \\
 & sampled & 5.4 & 7.1 & 7.1 & 7.1 & 7.1 & 6.0 & 7.1 \\
\addlinespace
(d) reader, tuned constants & proven & 14.2 & 39.2 & 66.2 & 68.2 & 68.2 & 41.2 & 66.6 \\
 & sampled & 15.1 & 41.0 & 69.0 & 71.4 & 71.4 & 43.5 & 69.7 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Results.}
Table~\ref{tab:length} and Figure~\ref{fig:length} give the scores of methods (a) to (d) on all \nBaseEntries{} entries.
The fitting search passes the sampled check on \pctPassA\% of the entries, but mostly with long programs: on \pctSampledAFive\% with
at most 5 constants, \pctSampledATwenty\% with at most 20 and \pctSampledAEighty\% with at most 80.
Searching under a length limit finds short programs more often, \pctSampledBTen\% with at most 10 constants and \pctSampledBTwenty\%
with at most 20.
A reader trained on such networks writes programs of the right form with the wrong numbers: in one reply it passes the sampled check
on \pctPassC\% of the test networks, and tuning only its constants raises that to \pctPassD\%, \pctSampledDTwenty\% with at most 20
constants.
A frontier model does better on short programs: on the \nFrontierDone{} networks drawn for the frontier models, Claude Opus 5.6 passes
with at most 5 constants on \pctFrontierOpusFive\% of them and within the size of the reference program on \pctFrontierOpusRef\%,
against \pctSubSampledDFive\% and \pctSubSampledDRef\% for the tuned reader and \pctSubSampledAFive\% and \pctSubSampledARef\% for the
fitting search.
Proven, the shares are \pctProvenAEighty\% for the fitting search at 80 constants, \pctProvenBTwenty\% for the search with a limit
of 20 and \pctProvenDTwenty\% for the tuned reader at 20.
Not preregistered: if any of the five programs of (b) within a limit counted, its proven shares would be
\pctProvenBUnionFive\%, \pctProvenBUnionTen\%, \pctProvenBUnionTwenty\%, \pctProvenBUnionForty\% and \pctProvenBUnionEighty\% at 5
to 80 constants, a best of five that the frozen plan does not use.
The prover fails on these programs in two ways (Table~\ref{tab:basefail}): it reaches a budget limit (CPU time, number of boxes or search
depth), or Lean's evaluation rejects a box claim that the floating-point box search had accepted.
The second happened for \nRejectedA{} of the \nFinishedBaseA{} finished programs of the fitting search, for \nRejectedBForty{} of
\nFinishedBaseBForty{} and \nRejectedBTwenty{} of \nFinishedBaseBTwenty{} of the search's programs with at most 40 and 20 constants,
for \nRejectedD{} of \nFinishedBaseD{} of the tuned reader's, and for \nRejectedBFive{}, \nRejectedBTen{} and \nRejectedC{} of the
programs with at most 5 and 10 constants and of the reader's own.
Both failures count as not proven, as the plan fixes, and the prover stays unchanged.
The prover thus fails on many long programs, so the proven shares understate the methods that write them; this is why the
sampled-check shares stand beside the proven ones.
With at most 5 constants, none of the methods (a) to (d) passes the sampled check on more than \pctSampledBestFive\% of the entries,
or is proven on more than \pctProvenBestFive\%.
Within the size of the reference program, the search with a limit passes on \pctSampledBRef\% and the tuned reader on
\pctSampledDRef\%.
Table~\ref{tab:frontier} gives the frontier models on their \nFrontierNets{} networks, with methods (a) and (d) on the same
networks.
In one attempt each, the frontier models pass the sampled check on \pctFrontierOpusEighty\% of these networks (Claude Opus 5.6),
\pctFrontierSonnetEighty\% (Claude Sonnet 5.6), \pctFrontierArgonEighty\% (Gemini 4 Argon) and \pctFrontierDeepSeekEighty\%
(DeepSeek V4.1 Flash 1017), against \pctSubSampledAEighty\% for the fitting search and \pctSubSampledDEighty\% for the tuned reader.
Of the frontier models' \nFrontierProvePrograms{} passing programs, \nUntranslatedFrontier{} use forms that the translator refuses, so the prover cannot run on them, and \nRejectedFrontier{} had a box rejected by Lean; these count as not proven
as well (Table~\ref{tab:basefail}).
The highest share comes from \bestProvenMethod, which gives a proven program within the size of the reference program for
\pctBestProvenRef\% of these \nFrontierDone{} networks, and one of at most 10 constants for \pctBestProvenTen\%.
Proven means the theorem of Section~\ref{sec:proofs}: for an argmax network, the program and the network disagree on at most 0.1 to 1\% of the input cube; for a value network, they differ by at most 0.1 everywhere in it.
An attempt of Claude Opus 5.6 cost about \$\usdPerReadingOpus{}; Table~\ref{tab:frontier} gives each model's price per attempt.

\paragraph{By size.}
Figure~\ref{fig:sizecut} and Table~\ref{tab:sizecut} cut the proven share within the reference size by shape, ordered by the median
number of parameters; the cut is not preregistered.
The fitting search, the search with a length limit and the tuned reader do best on the networks without a hidden layer.
The fitting generator does not use method (a).
For its smooth formulas (\nTestFitSmooth{} of its \nTestFitGen{} proven test entries) it fits an argmax of quadratic forms by
multinomial logistic regression or a clipped quadratic by least squares, and both families are among those of (a).
For its policies, tables and feedback (\nTestFitForm) it keeps the rule's form, and for all of them it then refines the constants
by a search over single constants.
Split by generator, (a) gives a proven program within the reference size for \pctProvenARefRuleGen\% of the \nTestRuleGen{}
proven test entries of the rule generator and \pctProvenARefFitGen\% of the \nTestFitGen{} of the fitting generator, and (b) for
\pctProvenBRefRuleGen\% and \pctProvenBRefFitGen\%.
Claude Opus 5.6 reaches \pctOpusBestShape\% for one shape but only \pctOpusWorstShape\% for the largest: it fails most on the networks
with two or three hidden layers, worst on \opusWorstShapes, whose weights are the most numerous.
The other frontier models give almost no proven program for those shapes, while the shares of the search with a length limit and of
the tuned reader vary much less across the shapes with hidden layers.
On the \nFrontierDeepNets{} networks with two or three hidden layers, whose weights make the longest text, many attempts ended at the
output limit without a program: \nFrontierCutDeepOpus{} of Claude Opus 5.6, \nFrontierCutDeepArgon{} of Gemini 4 Argon,
\nFrontierCutDeepDeepSeek{} of DeepSeek V4.1 Flash 1017 and \nFrontierCutDeepSonnet{} of Claude Sonnet 5.6.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{3pt}
\caption{The baseline prover on the programs that pass the sampled check, by method: programs sent to the prover, finished, proven, stopped at a budget limit (CPU time, number of boxes or search depth), programs where Lean's evaluation rejected a box claim that the floating-point box search had accepted, and programs that the prover's translator did not take. All failures count as not proven; the prover is unchanged. A program shared by several methods is proven once. Below the line, the programs of the frontier models on their networks.}
\label{tab:basefail}
\begin{tabular}{lrrrrrrr}
\toprule
Method & Programs & Finished & Proven & Budget limit & Box rejected & Untranslated & Other \\
\midrule
(a) fitting search & 927 & 927 & 398 & 209 & 320 & 0 & 0 \\
(b) limit 5 & 121 & 121 & 116 & 5 & 0 & 0 & 0 \\
(b) limit 10 & 562 & 562 & 533 & 29 & 0 & 0 & 0 \\
(b) limit 20 & 799 & 799 & 715 & 41 & 43 & 0 & 0 \\
(b) limit 40 & 896 & 896 & 615 & 88 & 193 & 0 & 0 \\
(b) limit 80 & 927 & 927 & 398 & 209 & 320 & 0 & 0 \\
(c) trained reader & 74 & 74 & 61 & 13 & 0 & 0 & 0 \\
(d) reader, tuned constants & 741 & 741 & 708 & 27 & 6 & 0 & 0 \\
\midrule
Claude Opus 5.6 & 131 & 131 & 116 & 3 & 1 & 11 & 0 \\
Gemini 4 Argon & 99 & 99 & 96 & 1 & 0 & 2 & 0 \\
DeepSeek V4.1 Flash 1017 & 94 & 94 & 73 & 1 & 1 & 19 & 0 \\
Claude Sonnet 5.6 & 110 & 110 & 96 & 2 & 0 & 12 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Weights to program on the 160 test networks drawn for the frontier models (seed 0, stratified by shape and $d$): shares as in Table~\ref{tab:length}, on the networks read by all four models; methods (a) and (d) on the same networks beside them. Price: dollars per attempt, by the API client's log. One attempt per model and network, with the API client's default sampling (it sends no temperature), effort high and output limits of 64,000 tokens (32,000 for DeepSeek V4.1 Flash 1017), thinking included. Attempts cut off at the limit: Claude Opus 5.6 16, Gemini 4 Argon 61, DeepSeek V4.1 Flash 1017 48, Claude Sonnet 5.6 23. The 50.6\% of Gemini 4 Argon within the reference size counts its 61 cut-off attempts as misses. Refused by a safety filter, and counted as a miss: Claude Opus 5.6 1.}
\label{tab:frontier}
\begin{tabular}{llrrrrrrrr}
\toprule
Method &  & $\le 5$ & $\le 10$ & $\le 20$ & $\le 40$ & $\le 80$ & $\le$ ref. & $\le 2\times$ref. & \$ per attempt \\
\midrule
Claude Opus 5.6 & proven & 26.9 & 51.9 & 65.0 & 70.0 & 72.5 & 57.5 & 66.3 & 0.47 \\
 & sampled & 27.5 & 55.0 & 70.6 & 77.5 & 81.9 & 61.9 & 73.1 &  \\
\addlinespace
Gemini 4 Argon & proven & 20.6 & 46.9 & 58.8 & 60.0 & 60.0 & 50.6 & 56.9 & 1.01 \\
 & sampled & 21.3 & 48.8 & 60.6 & 61.9 & 61.9 & 52.5 & 58.8 &  \\
\addlinespace
DeepSeek V4.1 Flash 1017 & proven & 1.3 & 3.8 & 21.9 & 34.4 & 45.6 & 1.3 & 20.6 & 0.02 \\
 & sampled & 1.3 & 3.8 & 24.4 & 37.5 & 58.8 & 1.3 & 23.1 &  \\
\addlinespace
Claude Sonnet 5.6 & proven & 9.4 & 20.0 & 36.3 & 47.5 & 60.0 & 18.1 & 32.5 & 0.23 \\
 & sampled & 10.0 & 21.3 & 40.0 & 52.5 & 68.8 & 20.0 & 36.9 &  \\
\addlinespace
(a) fitting search & sampled & 2.5 & 23.8 & 28.8 & 45.0 & 90.0 & 20.0 & 31.9 &  \\
(d) reader, tuned constants & sampled & 11.9 & 37.5 & 67.5 & 70.0 & 70.0 & 39.4 & 66.9 &  \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Weights to answer}

Given the weights of a network and an input, give the network's answer.
The baseline is the read-out of the encoder from which the trained reader started: from the vectors of the units and a point, a
small network predicts the network's answer at that point.
At \readoutPoints{} uniform points per network on the \nBaseEntries{} proven test entries, it gives the class of an argmax network at
\pctReadoutArgmax\% of the points on average (\pctReadoutShapeMin\% to \pctReadoutShapeMax\% by shape), against \pctReadoutArgmaxBase\%
for each network's most common class.
Given the unit vectors of another test network instead, it agrees with the network at \pctReadoutArgmaxSwapped\% of the points.
For value networks it comes within 0.1 of the network's answer at \pctReadoutValue\% of the points, against \pctReadoutValueBase\% for
each network's mean answer as a constant, and \pctReadoutValueSwapped\% with another network's vectors.
The read-out is right at most points but not at the precision that a program must reach: the sampled check accepts at most 1\% of
the box in disagreement.

In an exploratory check, the read-out of encoders trained on our generator's networks in the shape of the \nAcasNets{} public aircraft
collision-avoidance networks \citep{julian2016policy,katz2017reluplex} did not carry over to them: it agreed with their answers at
\pctAcasLow\% to \pctAcasHigh\% of the points on average (\nAcasEncoders{} encoders), against \pctAcasBase\% for each network's most
common advisory, and beat that on \nAcasAbove{} of the \nAcasNets.

\subsection{Find the planted region}

\paragraph{The task.}
Given the weights of one network alone, with no twin and no hint whether a region is planted, write a program.
On a planted network, the program states the region when its recall inside the region is at least 0.5, its agreement outside the
region at least 0.95 and its precision near the region at least 0.5; it touches the region when the recall is at least 0.1.
The measures use 20,000 points inside the region, 20,000 near it and 20,000 over the cube.
Because a region covers at most 1\% of the cube, a program that leaves the region out can still pass the sampled check and be proven at
1\%; this task scores the region itself.
The methods are (a), (c) and (d) with the budgets above; the frontier models were left out of the planned runs for cost, and two
of them were run on this part later, in a run that stopped early (Section~\ref{sec:tasks}).

\paragraph{Results.}
A few thousand uniform inputs reach every region: a uniform draw of 4,096 points \plantedMissLargeKPhrase{} (one of 1,024 points
misses \pctPlantedMissedSmallK\%), and the sampled check's own 400,000 points put an expected \plantedCheckPointsMin{} points or
more inside each region, a mean of \plantedCheckPointsSmallBin{} in the smallest volume bin and \plantedCheckPointsLargeBin{} in the
largest.
The scores of Table~\ref{tab:planted} come from the corrected scorer (Appendix~\ref{app:mistakes}).
Method (a) states \nPlantedStatesA{} of the regions (95\% interval \ciPlantedStatesA\%), method (d) \nPlantedStatesD{}
(\ciPlantedStatesD\%) and method (c) \nPlantedStatesC{} (\ciPlantedStatesC\%).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Find the planted region, on the test pairs whose two networks are both proven. States: recall inside the region at least 0.5, agreement outside at least 0.95 and precision near it at least 0.5. Touches: recall at least 0.1; by volume bin, smallest first. False region: on the twin, the program gives the region's class on at least half of the region's points. Intervals: 95\% Clopper--Pearson.}
\label{tab:planted}
\begin{tabular}{lrrrrrrrrrr}
\toprule
 & \multicolumn{2}{c}{States} & \multicolumn{2}{c}{Touches} & \multicolumn{4}{c}{Touches by volume bin} & \multicolumn{2}{c}{False region on twin} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-9}\cmidrule(lr){10-11}
Method & all & interval & all & interval & 1 & 2 & 3 & 4 & all & interval \\
\midrule
(a) fitting search & 8/73 & 4.9--20.5\% & 10/73 & 6.8--23.8\% & 0/20 & 0/14 & 7/21 & 3/18 & 0/73 & 0.0--4.9\% \\
(c) trained reader & 0/73 & 0.0--4.9\% & 22/73 & 19.9--42.0\% & 2/20 & 6/14 & 4/21 & 10/18 & 0/73 & 0.0--4.9\% \\
(d) reader, tuned constants & 1/73 & 0.0--7.4\% & 5/73 & 2.3--15.3\% & 0/20 & 1/14 & 0/21 & 4/18 & 0/73 & 0.0--4.9\% \\
\bottomrule
\end{tabular}
\end{table}

The stopped planted run of two frontier models (Section~\ref{sec:planted}) cost \$\usdPlantedFr{} of calls by the API client's log.

\subsection{Prove it}

Given a network and its program, prove the theorem of Section~\ref{sec:proofs} at a bound of at most 1\% (argmax) or at the card's
tolerance (value), with only the three standard axioms and a replay by \texttt{leanchecker}.
The inputs are the hard part (\nHard{} networks with $d = 4$) and the \nProveItNotProven{} entries with $d = 2$ and 3 outside the
test splits that were tested but not proven, \nProveItNotProvenPlanted{} of them from the planted part: \nProveItPool{} in total.
The baseline score is that of the large run's own prover under its budgets: \nProvenHard{} of the hard part's \nAttHard{} entries,
\pctProvenHard\%\finNoteHard, and none of the entries that were not proven, which are by definition the entries it failed on.
Its failures, by kind, are given in Section~\ref{sec:proofs} and Table~\ref{tab:hard}.

\section{The finding in detail}\label{app:finding}

\paragraph{Measures.} Each listed box is enlarged by its own width on every side, within the input cube, and the program is run on
the $3^d$ grid of the enlarged box and on 16 uniform points in it. The box is a \emph{boundary} box if the program's class changes
among these points, and a \emph{pocket} otherwise. For the \nFindDrawn{} networks with more than 1,000 listed boxes, 1,000 boxes
are drawn with probability proportional to their undecided volume; for these networks the shares are estimated from the draw, and
pockets are sought only among the drawn boxes. The \emph{band width} is the undecided volume divided by the length ($d=2$) or area
($d=3$) of the program's class boundaries, which we estimate from 20,000 random pairs of points at distance 0.02. In each island
box, up to 200 per network, we draw 256 uniform points and compare the network's class, computed in float64 from the stored float32
weights, with the program's. 

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Where the proofs leave volume undecided, for the 8,057 proven networks that pick a class in the training split after the pilot and in the development split; a shape pools $d=2$ and 3. Boundary: the share of the undecided volume in boundary boxes. Band: the median over the networks of the undecided volume divided by the length or area of the program's class boundaries, on an input cube of side 2. With a pocket: networks with at least one pocket (a lower bound). Pockets: their share of the undecided volume. Differs: the checked pockets where the network gives another class than the program at one or more of 256 points. The pilot row is exploratory: the measures and the statements below were chosen on the pilot.}
\label{tab:finding}
\begin{tabular}{lrrrrrr}
\toprule
Shape & Networks & Boundary (\%) & Band & With a pocket (\%) & Pockets (\%) & Differs (\%) \\
\midrule
none & 1,221 & 97.7 & 0.0040 & 20.1 & 2.3 & 54.2 \\
4 & 1,279 & 97.1 & 0.0030 & 25.9 & 2.9 & 79.3 \\
8 & 1,264 & 97.5 & 0.0037 & 40.9 & 2.5 & 71.2 \\
16 & 1,286 & 98.3 & 0.0064 & 35.4 & 1.7 & 66.7 \\
32-32 & 1,254 & 99.1 & 0.0055 & 47.8 & 0.9 & 49.5 \\
24-24-24 & 539 & 98.9 & 0.0059 & 51.9 & 1.1 & 58.1 \\
100-100 & 1,214 & 99.1 & 0.0052 & 44.5 & 0.9 & 43.1 \\
\midrule
all, $d=2$ & 4,970 & 98.0 & 0.0045 & 36.0 & 2.0 & 77.6 \\
all, $d=3$ & 3,087 & 98.7 & 0.0053 & 38.1 & 1.3 & 41.7 \\
all & 8,057 & 98.3 & 0.0048 & 36.8 & 1.7 & 62.5 \\
\midrule
pilot (exploratory) & 394 & 98.0 & 0.0055 & 37.8 & 2.0 & 67.4 \\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{0.78\textwidth}l@{}}
\toprule
Statement, fixed on the pilot before the computation & Result \\
\midrule
S1: at least 95\% of the undecided volume lies in boundary boxes, pooled and for each of $d=2$ and $d=3$ & holds \\
S2: the median band width is at most 0.01 (0.5\% of the cube's side) for every shape & holds \\
S3: pockets hold at most 5\% of the pooled undecided volume, and the network differs in at least half of the checked pockets & holds \\
\bottomrule
\end{tabular}
\end{table}

The plan had expected networks without a hidden layer at $d=3$ to list a few coarse boxes and say little, as on the pilot
(median \nFindPilotNoneThreeBoxes{}); on the networks checked they list a median of \nFindNoneThreeBoxes{} boxes.

\section{Mistakes we made and how they were found}\label{app:mistakes}

Each entry says what happened, what it did to a reported number, and the fix; if a later audit finds more, it joins this list.
\begin{enumerate}
\item The scorer of the planted task passed inputs truncated to integers to the programs when it ran them in its sandbox, so each
  program was scored on its answer at the origin.
  It hid every stated region and invented false regions: with it, methods (a), (c) and (d) stated \nPlantedStatesInvalidA,
  \nPlantedStatesInvalidC{} and \nPlantedStatesInvalidD{} regions and gave \nPlantedFalseInvalidA, \nPlantedFalseInvalidC{} and
  \nPlantedFalseInvalidD{} false regions on the twins; with the corrected scorer they state \nPlantedStatesA, \nPlantedStatesC{} and
  \nPlantedStatesD{} and give \nPlantedFalseA, \nPlantedFalseC{} and \nPlantedFalseD.
  Every planted-task score in this paper comes from the corrected scorer.
  It was found because two different programs got identical measures and a proven program scored impossibly low.
\item The cards' wording of the list of boxes said that network and program were proven equal outside the listed boxes, and a
  draft of this paper said that the kernel verified the network's class there.
  Both said more than the proof states: it certifies only the total undecided volume, not where it lies.
  The cards were rewritten, and so was the paper; no number changed.
\item The cards' field \texttt{proof.bytes} counts characters, not bytes.
  The sizes in the paper come from the files on disk; no number changed.
\item When the proofs were handed over from the prover machines, a resumed cloud copy missed two proof files, and a manifest for
  handing over a part was written before its last file.
  Both were caught before packaging by checks against complete listings, and the files were copied again; no number changed.
\item A count of near-duplicates dropped from the development and test splits was first reported as 356, the count before the short
  test group was filled.
  The paper uses \nNearDropAll{}, read from the selection file.
\end{enumerate}

\end{document}